\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{HTML}{16476B}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\newcommand{\PaperTitle}{Uniform Rank Bounds and Common Rank-One Bases for Permutation-Invariant Tensors}
\newcommand{\VersionDate}{December 30, 2026}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries \PaperTitle}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace \VersionDate}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\allowdisplaybreaks[1]

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Can one choose rank-one tensors before seeing the tensor to be
decomposed, yet pay a cost close to its own asymptotic rank?
We consider tensors invariant under simultaneous permutations of
$N$ word positions on $k$ legs. Fix $k\ge2$ and alphabet sizes $d_i\ge1$.
For all sufficiently large $N$ and any prescribed letter counts on
the legs, the ambient space has an ordered rational rank-one basis.
Every invariant tensor of asymptotic rank $\alpha$ uses only the first
$\lfloor\alpha^{1+o(1)}\rfloor$ terms. The basis works at every threshold
over every field of characteristic zero. The $o(1)$ is uniform in the
tensor, contents and field as $N\to\infty$.
For full word spaces the bound is $\lfloor L_N\alpha^{1+o(1)}\rfloor$,
where $L_N=\prod_i\binom{N+d_i-1}{N}$ counts content tuples.
At $\alpha\le1$ the minimum size of a common spanning set is $L_N$.
For individual tensors the bound $R\le\alpha^{1+o(1)}$ can fail on
full words, as examples with ordinary rank $R=3$ and $\alpha=2$ show.

We prove $R\le 2^{o(N)}\alpha$ for invariant tensors on full words,
allowing both the tensor and the characteristic-zero field to vary with $N$.
Finitely many Taylor coefficients reduce the comparison to
growth estimates for fixed tensors. Specialization transfers the
resulting equations across fields. For prescribed contents and slowly
growing $\alpha$, we count letter patterns at shared positions.
Local signed sums recover the shared indices, giving bounds on both
ranks. The expansion also bounds the dimension of the span below each
threshold, which lets us order the basis.
\end{abstract}

\section{Introduction}

The rank of a tensor measures the length of a shortest decomposition
into pure tensors. Taking many copies together can reduce the cost
per copy. For one fixed tensor, asymptotic rank describes the resulting
exponential growth. What if the tensor itself changes with the number
of positions? Permuting the copies simultaneously on all legs fixes
every Kronecker power and hence every linear combination of such powers.
How much does this symmetry alone control the cost of decomposing
a \emph{single} input? Can the decompositions share their rank-one terms?

Fix $k\ge2$ and alphabets $I_i$ of sizes $d_i\ge1$, $1\le i\le k$.
A word of length $N$ on leg $i$ belongs to $I_i^N$.
For sets of words $U_i$ closed under permuting positions, put
\[
 V(U,K)=\bigotimes_{i=1}^k K^{U_i}.
\]
Its elements are arrays $X(w_1,\dots,w_k)$. Call $X$ invariant if
$X(w_1\circ\sigma,\dots,w_k\circ\sigma)=X(w_1,\dots,w_k)$ for
every $\sigma\in S_N$ and every tuple of words. Write $P_N(K)$ for
the invariant subspace when $U_i=I_i^N$ for all $i$. We also take
$U_i=\Omega_i$, the set of words with specified numbers of
occurrences of each letter on leg $i$. These numbers are the
\emph{content} of the word and can be zero.

Throughout, rank $R_K$ refers to the $k$ legs. In the Kronecker
product $\boxtimes$, we group the copies separately on each leg.
Write
\[
 \alpha_K(X)=\widetilde R_K(X)=\inf_{m\ge1}R_K(X^{\boxtimes m})^{1/m},
 \qquad D=\prod_i d_i,\qquad p_N=\binom{N+D-1}{D-1}.
\]
Here $N$ stays fixed as $m\to\infty$. The roots converge to the
infimum by Lemma~\ref{lem:geometric}. We abbreviate $\alpha=\alpha_K(X)$.

\subsection{Results}

\begin{theorem}[Ordered bases]\label{thm:bases}
Take prescribed contents ($U_i=\Omega_i$ for all $i$) or full words
($U_i=I_i^N$ for all $i$). In each setting there are $N_0$ and a
positive sequence $\delta_N\to0$ depending only on $k,d_1,\ldots,d_k$.
For every $N\ge N_0$ and, in the first setting, for every choice of contents,
$V(U,\mathbb Q)$ has an ordered basis $B_1,\ldots,B_M$ of rational
rank-one tensors, where $M=\dim_{\mathbb Q} V(U,\mathbb Q)$.
For every field $K$ of characteristic zero and every invariant
$X\in V(U,K)$, the coordinates in the extended basis vanish for
\[
  j >
  \begin{cases}
    \alpha_K(X)^{1+\delta_N} & \text{for prescribed contents},\\[2pt]
    L_N\alpha_K(X)^{1+\delta_N} & \text{for full words},
  \end{cases}
  \qquad L_N=\prod_i\binom{N+d_i-1}{N}.
\]
The coordinates are fixed rational linear forms in the entries of $X$.
For full words, the first $L_N$ tensors suffice at $\alpha_K(X)\le1$.
Any set whose $K$-span contains all such invariant tensors must
have at least $L_N$ elements.
\end{theorem}

The order precedes the field, the input and the threshold. For any
real $u\ge1$, replacing $\alpha_K(X)$ by $u$ gives one prefix for
the entire sublevel set, capped at the dimension. The basis elements
need not be invariant. We give no effective bound on $N_0$ or
algorithm for finding the basis.

\begin{theorem}[Relative comparison]\label{thm:relative}
For every $\varepsilon>0$ there is $N_0$ such that for every $N\ge N_0$,
every choice of contents, every field $K$ of characteristic zero
and every invariant $X\in V(\Omega,K)$,
\[
  R_K(X)\le\alpha_K(X)^{1+\varepsilon}.
\]
The estimate also holds for a tensor on subspaces of the individual
legs if its image in $V(\Omega,K)$ is invariant.
\end{theorem}

Any injective maps on the legs suffice, in particular inclusions
of submodules. Over every field of characteristic zero and for each $N\ge1$,
Example~\ref{ex:w} gives an invariant three-leg tensor $W$ on full binary
word spaces with $R_K(W)=3$ and $\alpha_K(W)=2$. Thus the individual bound fails for $\varepsilon=1/2$.

For prescribed contents the prefix bound implies the rank bound,
since each basis tensor has rank one. We prove Theorem~\ref{thm:relative}
first and use it to construct the bases. For large $\alpha$ we use
the following estimate on full words.

\begin{theorem}[Uniform comparison]\label{thm:uniform}
For every $\varepsilon>0$ there exists $N_0\ge1$ such that for every
field $K$ of characteristic zero, every $N\ge N_0$, and every
$X\in P_N(K)$,
\[
  R_K(X)\le 2^{\varepsilon N}\alpha_K(X).
\]
\end{theorem}

\begin{corollary}[Uniformity for powers]\label{cor:powers}
For $\varepsilon>0$ and $N_0$ as in Theorem~\ref{thm:uniform},
every tensor $T\in\bigotimes_i K^{I_i}$
over any field of characteristic zero satisfies
$R_K(T^{\boxtimes N})^{1/N}\le 2^\varepsilon\alpha_K(T)$
for $N\ge N_0$. Both $T$ and $K$ may vary with $N$.
\end{corollary}
\begin{proof}
Permuting copies preserves their product of entries, so the power
lies in $P_N(K)$. Apply Theorem~\ref{thm:uniform} and use $\alpha_K(T^{\boxtimes N})=\alpha_K(T)^N$
from Lemma~\ref{lem:power}.
\end{proof}

We derive Theorem~\ref{thm:uniform} from common generators.
Here $p_N=\dim P_N(K)$ by Section~\ref{sec:uniform}.

\begin{theorem}[Common rational generators]\label{cor:generators}
There are positive integers $c_N=2^{o(N)}$ with the following
property. For every $N\ge1$ and every real $u\ge1$ there is a set
of at most $p_N^2 c_N u$ tensors of rank one over $\mathbb Q$
in the full word space. For every field $K$ of characteristic zero,
their images under $\mathbb Q\hookrightarrow K$ span a space
containing all $X\in P_N(K)$ with $\alpha_K(X)\le u$.
\end{theorem}

The set may depend on $u$. The factor $p_N^2$ records the cost of
descent to $\mathbb Q$ and is absorbed by $2^{o(N)}$.
For Theorem~\ref{thm:bases} we need a finer descent at low ranks.

\subsection{Relation to earlier work}

Kaski and Micha{\l}ek \cite[Lemma 17 and Corollary 38, LIPIcs version]{KM}
bound ranks using the largest rank in a composition basis and
relate a worst-case exponent to maxima over invariant Specht tensors.
Bj\"orklund, Kaski, Koana and Nederlof \cite[Theorem 3.3]{BKKN}
prove equality of rank and asymptotic rank exponents for balanced
tripartitioning. Encoding $n$-subsets of a $3n$-set by binary words
of weight $n$ puts their tensors in Theorem~\ref{thm:relative} in
characteristic zero, since simultaneous relabelling preserves
tripartitions. Our bound applies to each input, even far below a
maximum. Alman, Conner, Micha{\l}ek and Vassilevska Williams
\cite[Theorem 1.1]{ACMW} compare asymptotic rank with side length
for arbitrary three-leg tensors.

For disjoint triples of sets of fixed sizes, Bharadwaj
\cite[Theorem 4.1]{Bharadwaj} determines the common growth exponent
of both ranks over a fixed field via rectangular matrix multiplication.
The admissible patterns depend on whether the characteristic is two.
Theorem~\ref{thm:leading} bounds both ranks at finite $N$ for a given
short incidence expansion on $k$ legs. The letter counts may vary with $N$.
The bounds involve the ranks of tensors that share indices among
participating legs.

Christandl et al.\ \cite[Theorems 1.2, 2.2 and Lemma 2.3, arXiv version]{CHNVZ}
study closed sublevel sets in a fixed format and spans of powers of
points in a closure. Their spanning argument may select different
points for different powers, so individual growth estimates give
no common threshold $N_0$. We reduce to a finite list at the cost
of a small loss of degree.

\subsection{How the proofs fit together}

Figure~\ref{fig:overview} outlines the proof. Group positions into
blocks of fixed length. Treat the counts of joint letters in
$\prod_i I_i$ within a block as one new letter. Symmetric functions
of these letters give homogeneous forms, with one variable per new letter.
The table relates these descriptions.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\hline
Tensor operation & Block function or form & Reference\\
\hline
Choose an orbit representative & Read a block function value & Proposition~\ref{prop:coords}\\
Fix some blocks & Take a Taylor coefficient & Lemma~\ref{lem:jet}\\
Group factors in a product & Multiply forms & Lemma~\ref{lem:ordered}\\
\hline
\end{tabular}
\end{center}

Passing from symmetric block functions to polynomial coefficients
introduces counting factors that are invertible in characteristic zero
(Lemmas~\ref{lem:recover} and~\ref{lem:jet}). Grouping repeated factors before symmetrizing
lets us pay each fixed tensor's growth constant only once. A finite
grid of growth bounds gives the comparison over a fixed field.
Over $\overline{\mathbb Q}$ we select rational vectors spanning
the relevant subspace. We transfer their coordinate equations by
specialization and decompose the vectors over $\mathbb Q$.

For prescribed contents, small asymptotic rank forces
low-dimensional flattenings. Averaging in characteristic zero
then gives an expansion in counts of letter patterns at common
positions. The bound on the number of requests for these patterns applies
to each term separately.
Local signed sums recover the indices shared by the legs of a maximal
term, even in the presence of cancellations. Corollaries~\ref{cor:errors}
and~\ref{cor:poly-support} describe the leading terms and the patterns
needed for polynomial growth. To order the basis we bound the
dimension of the span below each threshold and extend nested generating sets.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={font=\small,align=center},
  box/.style={draw=ink,rounded corners=2pt,minimum height=9mm,inner sep=4pt},
  arr/.style={->,thick,draw=ink}]
\node[box] (a) at (0,0) {Taylor tests\\and products (\S\S2--3)};
\node[box] (b) at (4.6,0) {Blocks and grid\\(\S\S4--6)};
\node[box] (c) at (9.2,0) {Uniform comparison\\(\S\S7--8)};
\node[box] (d) at (9.2,-1.7) {Mixed products\\(\S9)};
\node[box] (e) at (4.6,-1.7) {Incidence counts\\and extraction (\S\S10--13)};
\node[box] (f) at (0,-1.7) {Relative comparison\\(\S14)};
\node[box] (g) at (0,-3.3) {Ordered bases\\(\S15)};
\draw[arr] (a)--(b);
\draw[arr] (b)--(c);
\draw[arr,dashed] (c)--(d);
\draw[arr] (d)--(e);
\draw[arr] (e)--(f);
\draw[arr] (f)--(g);
\draw[arr] ([xshift=-8mm]c.south) -- ++(0,-.32) -| (f.north);
\draw[arr] (e.south) |- (g.east);
\end{tikzpicture}
\caption{Uniform comparison handles large ranks in Proposition~\ref{prop:dense}.
Proposition~\ref{prop:fixedmix} supplies the mixed-product bound independently
in every characteristic. The dashed arrow gives the alternative via
Theorem~\ref{thm:mixed} in characteristic zero. Section~\ref{sec:bases}
also uses the descent argument of Section~\ref{sec:uniform}.}
\label{fig:overview}
\end{figure}

\section{A finite family of Taylor tests}\label{sec:approx}

Let $K$ be any field and $B=K[x_1,\ldots,x_d]$.
Write $D_\alpha g$ for the coefficient of $y^\alpha$ in $g(x+y)$ and
$|\alpha|=\sum_i\alpha_i$. We use multiplicative valuations
$v:B\to\Gamma\cup\{0\}$, where $\Gamma$ is a totally ordered abelian
group, $0$ is absorbing and smaller than every group element,
$v(0)=0$, $v(1)=1$, $v(ab)=v(a)v(b)$ and
$v(a+b)\le\max(v(a),v(b))$. We allow a nontrivial kernel.
We require $v(p)\le1$ for every $p\in B$.
Thus $v(a)=1$ for $a\in K^\times$, by applying this bound to $a$
and $a^{-1}$. Radii belong to the ambient group $\Gamma$, even when
the nonzero values of $v$ generate a proper subgroup.

\begin{theorem}[Finite approximation]\label{thm:finite}
Let $(f_i)_{i\in I}$ be a nonempty family of nonzero polynomials in $B$.
For each $i$, choose a positive integer $s_i\ge\deg f_i$.
Given positive integers $t,A$, there is a nonempty $F\subseteq I$
with $|F|\le(tA+1)^d$ and the following property. For every totally
ordered abelian group $\Gamma$, every valuation $v:B\to\Gamma\cup\{0\}$
as above and every $r\in\Gamma$ with $0<r\le1$, the inequalities
\begin{equation}\label{eq:control}
  v(D_\alpha f_i)\le r^{t(s_i-|\alpha|)}
  \qquad(i\in F,\quad A|\alpha|\le s_i)
\end{equation}
imply
\begin{equation}\label{eq:conclusion}
  v(f_j)\le r^{(t-1)s_j}\qquad(j\in I).
\end{equation}
If $d\ge1$ and all $f_i$ are homogeneous of degrees $s_i$, one can
take $|F|\le(tA+1)^{d-1}$.
\end{theorem}

Theorem~\ref{thm:finite} bounds the number of indices selected and gives no
bound on their largest degree. The order-zero test controls $v(f_i)$ directly. Higher
orders probe $f_i(x+y)$, and the cutoff limits the fraction of
blocks we fix on the tensor side.

\subsection{A valuation after translation}

We use Gauss weights to combine all Taylor coefficients into a single valuation.
For $0<c\le1$ in $\Gamma$, set
\[
 w_c\left(\sum_\alpha b_\alpha y^\alpha\right)
       =\max_\alpha v(b_\alpha)c^{|\alpha|},\qquad
 V_c(g)=w_c(g(x+y)),
\]
where $b_\alpha\in B$ and the value of the zero polynomial is zero.

\begin{lemma}\label{lem:weighted}
The functions $w_c$ and $V_c$ are valuations, and
$v(g)\le V_c(g)\le1$ on $B$.
\end{lemma}
\begin{proof}
The upper bound for the value of a sum or a product follows by
applying the valuation inequality to each coefficient. For equality
on products suppose the two values are positive. In each factor
choose the lexicographically first exponent attaining the maximum,
say $\alpha$ and $\beta$. In any other pair summing to
$\alpha+\beta$, one exponent is strictly earlier than the
corresponding choice. Its weighted value is strictly smaller, so the
chosen product is the unique largest contribution at that exponent.
A unique largest contribution retains its value in a sum by applying
the valuation inequality also to the reverse subtraction. This proves
multiplicativity. Translation is a ring homomorphism, and its constant
coefficient in $y$ is $g$. The remaining bounds follow.
\end{proof}

\begin{lemma}\label{lem:top}
If $0\ne h\in B$ has degree at most $e$, then $V_c(h)\ge c^e$.
With $q=tA$ and $c=r^q$, every index $i$ satisfying
\eqref{eq:control} has $V_c(f_i)\le r^{ts_i}$.
\end{lemma}
\begin{proof}
Choose a monomial of highest total degree in $h$. Its coefficient
is a nonzero scalar and is unchanged as the coefficient of the
corresponding monomial in $y$ after translation. This gives the
lower bound over any field. For $j=|\alpha|$ with $Aj\le s_i$,
the test bounds the weighted value by $r^{t(s_i-j)+qj}\le r^{ts_i}$.
For $Aj>s_i$ the weight alone gives $r^{qj}\le r^{ts_i}$.
\end{proof}

\subsection{Counting independent multiples}

Use $H_e=B_{\le e}$ for the general assertion of the theorem
and $H_e=B_e$, the homogeneous component of degree $e$, for the
homogeneous assertion. Put $b=d$ or $b=d-1$, respectively.

\begin{lemma}\label{lem:simplex}
For every $e\ge1$ and integer $q\ge1$,
$\dim H_{(q+1)e}\le(q+1)^b\dim H_e$.
\end{lemma}
\begin{proof}
Divide each exponent of a monomial by $q+1$. The quotients sum
to at most $e$. Recording them and all residues suffices in the
general case. In the homogeneous case choose one variable, omit
its residue and increase its quotient so that the quotients sum
to $e$. This still gives an injection. The other exponents can be
read off directly and the omitted exponent is determined by the
original total degree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Set $q=tA$ and start with $F=\varnothing$. If the implication fails, record a
witness $v,r$ and an index $j$ violating \eqref{eq:conclusion}.
Adjoin $j$ to $F$. For any finite initial sequence of additions
choose a positive common multiple $e$ of the integers $s_i$ in that sequence.
At this one scale assign to each chosen index the space
\[
                     U_i=f_i^{qe/s_i}H_e\subseteq H_{(q+1)e}.
\]
Multiplication is injective, so each space has dimension $\dim H_e$.
For the witness to the addition of $j$, take $c=r^q$.
By Lemmas~\ref{lem:weighted} and~\ref{lem:top}, the sum of the
previous spaces has $V_c$-values at most $r^{tqe}$.
On the other hand, for $0\ne h\in H_e$,
\[
 V_c(f_j^{qe/s_j}h)
    \ge v(f_j)^{qe/s_j}c^e
    > r^{(t-1)qe}r^{qe}=r^{tqe}.
\]
Thus the spaces form a direct sum. Lemma~\ref{lem:simplex} rules
out even a finite sequence of $(q+1)^b+1$ additions. The choice of
$e$ after the sequence is what allows unbounded degrees. If no tests
were needed, we may include any one index.
\end{proof}

\section{Products with a bounded loss of degree}\label{sec:products}

We now assume $\operatorname{char}K=0$. Keep the notation of
Theorem~\ref{thm:finite} and suppose $f_i$ is homogeneous of degree
$s_i$. The next result turns valuation inequalities into linear
combinations of products.

\begin{theorem}[Product approximation]\label{thm:products}
Fix integers $t\ge1$ and $A\ge2$. There are a finite nonempty
$F\subseteq I$, an integer $L\ge1$ and an integer $c\ge0$ with the
following properties. Form the finite list
\[
 \mathcal G=(D_\alpha f_i)_{i\in F,\ A|\alpha|\le s_i,\ D_\alpha f_i\ne0}.
\]
Each $g\in\mathcal G$ has positive degree, and $L$ is a common multiple of these degrees.
For any $j\in I$ put
\[
 m=s_j,\qquad n=\left\lfloor\frac{(t-1)m}{tL}\right\rfloor,
 \qquad \kappa =\max(0,n-c).
\]
Then $f_j$ belongs to the $K$-linear span of products
\begin{equation}\label{eq:products}
     x^\beta\prod_{\ell=1}^\kappa  g_\ell^{\,L/\deg g_\ell},
     \qquad g_\ell\in\mathcal G,\qquad |\beta|=m-\kappa L .
\end{equation}
The residual degree satisfies
\[
  0\le m-\kappa L\le m/t+L(c+1).
\]
\end{theorem}

At most a fraction $1/A$ of the degree is lost when taking a Taylor
coefficient. We can also choose $t$ as large as needed to control the
fraction of the degree left in the residual monomial. The constant
$L(c+1)$ may depend on the family and on both parameters.

\subsection{Two facts about the Rees algebra}

For an ideal $J\subset B$, set $S=B[JZ]\subseteq B[Z]$, where $Z$
is an indeterminate. A polynomial belongs to $S$ precisely when
its coefficient of $Z^i$ belongs to $J^i$ for each $i$.
We use the Rees algebra description of the integral closure of $J^n$,
writing $x\in\overline{J^n}$ when $xZ^n$ is integral over $S$.
This is the homogeneous description in
\cite[Proposition 5.2.1]{SH}. For the usual valuative criterion
for ideals see \cite[Theorem 6.8.3]{SH}. We use a version with a
free radius, obtained directly from the ring criterion.

\begin{lemma}\label{lem:criterion}
Let $a\in B$ and $n\ge0$. Suppose that for every totally ordered
abelian group $\Gamma$, every valuation $v:B\to\Gamma\cup\{0\}$
bounded by one on $B$ and every $r\in\Gamma$ with $0<r\le1$,
\[
   \bigl(v(y)\le r\ \text{for all }y\in J\bigr)
   \quad\Longrightarrow\quad v(a)\le r^n.
\]
Then $a\in\overline{J^n}$.
\end{lemma}
\begin{proof}
Let $T$ be the integral closure of $S$ in $L_0=\operatorname{Frac}(B[Z])$.
It suffices to put $x=aZ^n$ in every valuation ring of $L_0$
containing $T$. Indeed, if $x\notin T$, then $x\ne0$ and $x^{-1}$
is a nonunit in $T[x^{-1}]$. Otherwise $x\in T[x^{-1}]$ would give
a monic equation for $x$ over $T$ after clearing denominators.
Localize at a maximal ideal containing $x^{-1}$. A valuation ring of
$L_0$ dominating this local ring exists by \cite[Lemma 10.50.2]{Stacks}.
It contains $T$ and excludes $x$.

Take the valuation $w$ of any valuation ring containing $T$ and restrict
it to $v$ on $B$, keeping the same target $\Gamma\cup\{0\}$.
When $w(Z)\le1$ the assertion follows from $v(a)\le1$.
Otherwise put $r=w(Z)^{-1}\in\Gamma$. For $y\in J$ we have
$yZ\in S$, so $v(y)\le r$. Our hypothesis gives $w(aZ^n)\le1$.
\end{proof}

The next containment is standard. See
\cite[Proposition 5.2.5]{SH} for the connection with finite
generation. The stronger Brian\c{c}on--Skoda bound for a regular
ring of dimension $d\ge1$ gives $c=d-1$
\cite[Theorem 13.3.3 and Corollary 13.3.4]{SH}. We include the
finite-generation proof because any fixed loss suffices here.

\begin{lemma}\label{lem:loss}
For every nonzero ideal $J$ there is a $c\ge0$ such that
$\overline{J^n}\subseteq J^{\max(0,n-c)}$ for all $n\ge0$.
\end{lemma}
\begin{proof}
Write $L_0=\operatorname{Frac}(B[Z])$. It is also the fraction field
of $S$. Indeed, take $0\ne a\in J$ and multiply the numerator and
denominator of a fraction in $L_0$ by $a^b$, where $b$ bounds their
two $Z$-degrees. Now both polynomials belong to $S$.

The ring $S$ is a finitely generated domain over $K$.
By Noether normalization, it is module-finite over a polynomial
subring $P$ over $K$. The extension $L_0/\operatorname{Frac}(P)$
is finite and separable, since $K$ has characteristic zero.
The integral closure of the normal Noetherian domain $P$ in this
extension is a finite $P$-module. By transitivity of integrality,
the integral closure of $S$ in $L_0$ is a $P$-submodule of that
finite module, hence is finite over $P$ and over $S$. Its intersection
with $B[Z]$ is again a finite $S$-module, since $S$ is Noetherian.

Let $c$ bound the $Z$-degrees of a finite set of generators of
this intersection. In a multiple of a generator by an element of $S$,
a contribution to the coefficient of $Z^n$ uses an $S$-coefficient
of index at least $\max(0,n-c)$. It therefore lies in
$J^{\max(0,n-c)}$. Taking sums and applying this observation to $xZ^n$
proves the result.
\end{proof}

\subsection{From the tests to the products}

\begin{lemma}\label{lem:taylor-degree}
For a homogeneous polynomial $f$ of degree $s$, every nonzero
$D_\alpha f$ is homogeneous of degree $s-|\alpha|$.
\end{lemma}
\begin{proof}
Replacing each $x_i$ by $x_i+y_i$ takes every monomial of degree $s$
to a sum of monomials of combined degree $s$ in $x$ and $y$.
Taking the coefficient of $y^\alpha$ gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:products}]
Take $F$ from Theorem~\ref{thm:finite}. By Lemma~\ref{lem:taylor-degree}
and $A\ge2$, the retained coefficients have positive degrees.
Let $L$ be the product of their degrees, counted with repetitions.
Form the ideal
\[
     J=(g^{L/\deg g}:g\in\mathcal G).
\]
It is nonzero because $D_0 f_i=f_i$ and $F$ is nonempty.

We claim $f_j\in\overline{J^n}$ for every $j$. In
Lemma~\ref{lem:criterion}, suppose $v(y)\le r$ for $y\in J$.
For $g\in\mathcal G$ of degree $d_g$, we have
\[
   v(g)^{L/d_g}\le r,\qquad v(g)^{tL}\le r^{td_g}.
\]
View $v^{tL}$ as a valuation with the same target
$\Gamma\cup\{0\}$. The preceding inequalities give
\eqref{eq:control} with this valuation and the original radius $r$.
Taking a power of $v$ avoids extracting roots of $r$, which may be absent from $\Gamma$.
By \eqref{eq:conclusion},
\[
 v(f_j)^{tL}\le r^{(t-1)m}\le r^{ntL}.
\]
Since $tL>0$, we obtain $v(f_j)\le r^n$, proving the claim.

Choose $c$ once for this ideal by Lemma~\ref{lem:loss}.
Then $f_j\in J^\kappa$. Expand the coefficients of the products of $\kappa$
generators into monomials and project the result to degree $m$.
Each product has degree $\kappa L$, so exactly the monomials of degree
$m-\kappa L$ contribute. This proves \eqref{eq:products}, with the empty
product allowed. Finally, $\kappa \le n$ gives $\kappa L\le m$, and
$(t-1)m<tL(n+1)\le tL(\kappa +c+1)$ gives the stated upper bound on
the residual degree.
\end{proof}

\section{Rank bounds in block coordinates}\label{sec:blocks}

A \emph{joint letter} is a tuple of local letters in
$\mathcal A=\prod_i I_i$, with $|\mathcal A|=D$.
We regard tensors as functions $X:\mathcal A\to K$.
The rank is the least $r$ for which
\begin{equation}\label{eq:rank}
  X(x)=\sum_{a=1}^r c_a\prod_{i=1}^k u_{a,i}(x_i),
  \qquad c_a\in K,\quad u_{a,i}:I_i\to K.
\end{equation}
We allow $r=0$. At length $N$ the local index sets become $I_i^N$.
The product $\boxtimes$ pairs the two indices on each leg, so that
the entry at $((x_i,y_i))_i$ is $X(x)Y(y)$.

We record the elementary rank properties used below. The arguments
work over arbitrary fields.

\begin{lemma}\label{lem:rank}
Rank is at most the number of entries and vanishes exactly on the zero
tensor. It is subadditive for sums and submultiplicative for
$\boxtimes$. Scalar multiplication and substitution of a separate map
$f_i:J_i\to I_i$ at each leg cannot increase rank.
\end{lemma}
\begin{proof}
Expand in products of coordinate indicators to get the first bound.
The empty sum gives the zero assertion. Concatenate decompositions for
addition, and multiply their terms in pairs for $\boxtimes$.
Absorb a scalar into the $c_a$, and compose each $u_{a,i}$ with $f_i$
for a substitution.
\end{proof}

\begin{lemma}\label{lem:geometric}
Local substitutions cannot increase $\alpha_K$. For $X\ne0$,
$1\le\alpha_K(X)\le R_K(X)$. If $z\ge1$ and
$z>\alpha_K(X)$, there is a constant $C=C(X,z)\ge1$ such that
\[
  R_K(X^{\boxtimes n})\le C z^n\qquad(n\ge0).
\]
In particular, $R_K(X^{\boxtimes n})^{1/n}\to\alpha_K(X)$ as $n\to\infty$.
\end{lemma}
\begin{proof}
Substitution acts separately on every copy. All powers of a nonzero
tensor have a nonzero entry, obtained by repeating any nonzero entry.
Use the first power for the upper bound. For the geometric estimate,
choose $a\ge1$ with $R_K(X^{\boxtimes a})<z^a$ by the infimum.
This gives no bound on $a$. Write $n=aq+r$ with $0\le r<a$. Splitting the local words into
consecutive parts gives
\[
  R_K(X^{\boxtimes n})
  \le R_K(X)^r R_K(X^{\boxtimes a})^q
  \le (R_K(X)+1)^a z^n.
\]
The zeroth power is the constant $1$ on the tuple of empty words.
For $X\ne0$, taking $n$th roots and then letting $z$ decrease to
$\alpha_K(X)$ gives convergence to the infimum. For $X=0$ all
positive powers vanish.
\end{proof}

\begin{lemma}\label{lem:power}
For every $m\ge1$,
$\alpha_K(X^{\boxtimes m})=\alpha_K(X)^m$.
\end{lemma}
\begin{proof}
Restricting the infimum for $X$ to multiples of $m$ gives one
inequality. For every $n\ge1$, local reindexing and
submultiplicativity give
\[
  \alpha_K(X^{\boxtimes m})^n\le R_K(X^{\boxtimes mn})
                   \le R_K(X^{\boxtimes n})^m.
\]
Take $n$th roots and the infimum.
\end{proof}

\subsection{One representative per orbit}

Write $\mathcal S_h$ for the set of multisets of $h$ letters from $\mathcal A$.
The profile of a word is the multiset of its letters. The
\emph{joint block profile} records all $h$ joint letters of a
block with their multiplicities, forgetting their order.
At $N=mh$ group each local word into $m$ consecutive blocks of
length $h$. If $p:\mathcal S_h^m\to K$, write $\mathcal L p$ for the tensor whose entry
is $p(s_1,\ldots,s_m)$ at any tuple of local words with successive
joint block profiles $s_1,\ldots,s_m$.

\begin{proposition}\label{prop:coords}
Every $X\in P_{mh}(K)$ has a unique expression as $\mathcal L p$ in grouped
coordinates. The function $p$ is invariant under permutations of the
$m$ blocks. For any $0\le b\le m$ and $w\in \mathcal S_h^b$, define
$p_w(v)=p(v,w)$. Then
\[
  R_K(\mathcal L p_w)\le R_K(X),\qquad
  \alpha_K(\mathcal L p_w)\le\alpha_K(X).
\]
\end{proposition}
\begin{proof}
Choose a representative word for each multiset. Two words of equal
profile are related by a position permutation. For each letter, pair
the two sets of its occurrences by a bijection and take the union of
these bijections. Within each block this permutation acts on all legs
at once. Invariance therefore allows us to read the entry from the
chosen representatives. These entries determine $p$, and permutations
of entire blocks preserve them. Grouping and ungrouping are inverse
local substitutions. To realize $p_w$, on leg $i$ append the $i$th
components of the chosen representatives for $w$. The two inequalities
follow from Lemmas~\ref{lem:rank} and~\ref{lem:geometric}.
\end{proof}

In particular the two restriction inequalities hold for every
$p$ with $X=\mathcal Lp$. In general symmetry of $p$ ensures
invariance under permutations within blocks and permutations of
whole blocks. We do not infer invariance under all of $S_{mh}$
from these two symmetries.

\subsection{Compression and leftover positions}

\begin{lemma}\label{lem:compress}
Let $d=|\mathcal S_h|=\binom{D+h-1}{h}$. If $p$ is in the linear span of
a set of functions $q:\mathcal S_h^m\to K$ satisfying $R_K(\mathcal Lq)\le B$
for some $B\ge0$, then $R_K(\mathcal Lp)\le d^mB$.
\end{lemma}
\begin{proof}
The formula for $d$ counts multisets of size $h$.
Choose a basis of the span from the given functions.
There are at most $d^m$ basis elements, since this is the number of
arguments in $\mathcal S_h^m$. Apply $\mathcal L$ to the basis expansion and use
Lemma~\ref{lem:rank}. The bound is independent of the number of
functions used to specify the span.
\end{proof}

\begin{lemma}\label{lem:tail}
Let $X\in P_{a+r}(K)$, and write $X_y$ for the coefficient tensor
obtained by fixing the last $r$ joint letters to $y\in\mathcal A^r$.
Then $X_y\in P_a(K)$ and $\alpha_K(X_y)\le\alpha_K(X)$.
Moreover,
\[
   R_K(X)\le\sum_{y\in\mathcal A^r}R_K(X_y).
\]
Thus a bound $B$ on all these ranks gives $R_K(X)\le D^r B$.
\end{lemma}
\begin{proof}
Extend permutations of the first $a$ positions by the identity on
the tail. Fixing the tail is a local substitution. In a decomposition
of $X_y$, multiply each local factor by the indicator that the last
$r$ positions on its leg equal the prescribed local word.
Summing over $y$ reconstructs $X$, since exactly one tail matches
each entry.
\end{proof}

\section{From polynomial products to rank}\label{sec:transfer}

Let $\mathcal S=\mathcal S_h$ be the block profiles. For
$w\in\mathcal S^m$ put $a(w)_s=|\{j:w_j=s\}|$ for $s\in\mathcal S$.
For $p:\mathcal S^m\to K$ define the homogeneous form in $K[x_s:s\in\mathcal S]$
\[
  F(p)=\sum_{w\in\mathcal S^m}p(w)x^{a(w)}.
\]
Call $p$ an \emph{ordered representative} of $F(p)$ and measure
its rank by $R_K(\mathcal Lp)$. The representative need not be
symmetric. We can therefore group copies of each factor into one
Kronecker power before symmetrizing (Proposition~\ref{prop:rate}).

\begin{lemma}\label{lem:recover}
Suppose $\operatorname{char} K=0$, and $p$ is symmetric.
If $F(p)$ lies in the span of the $F(q)$ for which
$R_K(\mathcal L q)\le B$, where $B\ge0$, then
$R_K(\mathcal L p)\le d^m B$.
\end{lemma}
\begin{proof}
For symmetric $p$, the coefficient indexed by $a(w)$ equals $p(w)$
times the number of words with these counts. This number is positive
and hence invertible in $K$. Thus $F$ is injective on symmetric
functions. By linearity, $F(p)=F(q_0)$ for a linear combination $q_0$
of the given functions. Summing $q_0$ over all position permutations
gives a symmetric function with form $m!F(p)$, since permutations
preserve counts. By injectivity this sum is $m!p$. Every permutation
of a given $q$ still satisfies the rank bound by a local permutation
of the blocks. Since $m!$ is invertible, Lemma~\ref{lem:compress}
now applies to $p$ and the set of all those permuted functions.
\end{proof}

\begin{lemma}\label{lem:jet}
Suppose $p$ is symmetric on $\mathcal S^{m+n}$ and $w\in\mathcal S^n$.
Set $a=a(w)$ and $U=\sum_{s\in\mathcal S} x_s$. Then
\[
  D_a F(p)=\binom{m+n}{n} [x^a]U^n\cdot F(p_w).
\]
\end{lemma}
\begin{proof}
The form of the constant function $1$ in degree $j$ is $U^j$ by
expanding its product. The binomial theorem gives
$D_a U^{m+n}=\binom{m+n}{n}[x^a]U^n\cdot U^m$.
Compare coefficients of $x^b$ for $|b|=m$, writing $b=a(v)$.
Only words of counts $a+b$ contribute to the coefficient of
$y^a x^b$ after translation by $y$. All these words have the same
value $p(v,w)$ by symmetry. The coefficient in $D_a F(p)$ is
therefore $p(v,w)$ times the coefficient in $D_a U^{m+n}$.
Likewise $[x^b]F(p_w)=p(v,w)[x^b]U^m$. Both sides of the asserted
identity are homogeneous of degree $m$, by Lemma~\ref{lem:taylor-degree}
on the left, so these comparisons suffice.
\end{proof}

\begin{lemma}\label{lem:ordered}
For any functions $p,q$ on words of lengths $m,n$, respectively,
the function $s(v,w)=p(v)q(w)$ satisfies
\[
  F(s)=F(p)F(q),\qquad
  R_K(\mathcal Ls)\le R_K(\mathcal Lp)R_K(\mathcal Lq).
\]
For $u\ge0$ the form $F(p)^u$ admits a representative of rank at
most $R_K((\mathcal Lp)^{\boxtimes u})$ under $\mathcal L$.
A scalar multiple of a monomial of degree $r$ admits one of rank at
most $(D^h)^r$.
\end{lemma}
\begin{proof}
Splitting a word into its consecutive parts is a bijection and
counts add under concatenation. Expansion of the product gives the
identity. Under $\mathcal L$ the split is a local reindexing of
$\mathcal Lp\boxtimes\mathcal Lq$. For $u$ copies, using the product of
the values of $p$ on the $u$ consecutive parts realizes the entire
power by one such reindexing. Finally choose a word with the specified
monomial counts and assign the scalar to that word alone.
There are $(D^h)^r$ entries after applying $\mathcal L$, so
Lemma~\ref{lem:rank} gives the bound.
\end{proof}

\section{A finite grid of growth rates}\label{sec:grid}

Assume $\operatorname{char} K=0$. Fix the block length $h\ge1$ and
write $V=D^h$. Choose a real number $\delta>1$ and an integer $t\ge1$
such that
\begin{equation}\label{eq:rates}
  d\le\delta,\qquad V\le\delta^t.
\end{equation}

\begin{proposition}\label{prop:rate}
For each $1\le z\le\delta^t$ there is $C=C(K,I_i,h,\delta,t,z)\ge1$
such that
for every $m\ge1$ and every symmetric $p:\mathcal S^m\to K$ with
$\alpha_K(\mathcal Lp)\le z^m$,
\[
  R_K(\mathcal Lp)\le C (z\delta^4)^m.
\]
\end{proposition}
\begin{proof}
The zero function satisfies the bound. Take the family of forms
$F(p)$ for all remaining inputs in all positive degrees, with this
same $z$. If the family is empty, take $C=1$. Each form is nonzero
by the injectivity in Lemma~\ref{lem:recover}.
Apply Theorem~\ref{thm:products} with $A=t+1$ and the chosen $t$.

Consider one of its finitely many retained coefficients
$g=D_aF(p)$ of positive degree $s$, where the original degree is
$s+n$ and $|a|=n$. Since $(t+1)n\le s+n$, we have $tn\le s$.
Choose $w$ with $a(w)=a$. By Proposition~\ref{prop:coords} and the
same local substitution for any block function,
\[
  \alpha_K(\mathcal Lp_w)\le z^{s+n}
   \le z^s\delta^{tn}\le z^s\delta^s < (z\delta^2)^s.
\]
Lemma~\ref{lem:geometric} applied to $\mathcal Lp_w$ gives one
constant $C_g\ge1$ for all its powers.
By Lemmas~\ref{lem:jet} and~\ref{lem:ordered}, every power
$(g^{L/s})^u$ therefore has an ordered representative of rank at
most $C_g (z\delta^2)^{uL}$. Here $L$ is the common degree.
The scalar in Lemma~\ref{lem:jet} can be absorbed into the
representative. We may index the constants by occurrences in the
finite list if a coefficient occurs more than once.

For a form of degree $m$, write $r=m-\kappa L$ as in
Theorem~\ref{thm:products}. In each product, first group its $\kappa$
factors according to the selected coefficient. Write $u_g$ for these multiplicities, so
$\sum_g u_g=\kappa$. Thus the grouped product is
\[
 x^\beta\prod_{\substack{g\in\mathcal G\\u_g>0}}
                  (g^{L/\deg g})^{u_g},\qquad |\beta|=r.
\]
Include the residual monomial and use
Lemma~\ref{lem:ordered} on the resulting groups. The rank of a
representative is at most
\[
  V^r C_* (z\delta^2)^{\kappa L},\qquad C_*=\prod_g C_g.
\]
In particular, no $C_g$ is raised to a multiplicity.
From $tr\le m+e$ with $e=tL(c+1)$ and \eqref{eq:rates},
Lemma~\ref{lem:recover} yields
\[
 R_K(\mathcal Lp)\le d^m V^r C_* (z\delta^2)^{\kappa L}
 \le C_*\delta^e(z\delta^4)^m .
\]
The constant is uniform in $m$ and $p$.
\end{proof}

\begin{lemma}\label{lem:grid}
Under \eqref{eq:rates} there is $C\ge1$ such that for every $m\ge1$
and $X\in P_{mh}(K)$,
\[
 R_K(X)\le C\delta^{5m}\alpha_K(X).
\]
\end{lemma}
\begin{proof}
Use the largest of the constants in Proposition~\ref{prop:rate}
for $z=\delta^j$, $0\le j\le t$. Suppose $X\ne0$ and put
$\rho =\alpha_K(X)$. We have $1\le \rho \le V^m$ by
Lemmas~\ref{lem:rank} and~\ref{lem:geometric}. Take the least $j$
with $\rho \le(\delta^j)^m$. Then $j\le t$ and
$(\delta^j)^m\le \rho \delta^m$, also for $j=0$.
Use Proposition~\ref{prop:coords} to write $X=\mathcal Lp$ in
grouped coordinates. Apply Proposition~\ref{prop:rate} at that
grid value. The bound follows, and is immediate for $X=0$.
\end{proof}

\begin{theorem}[Fixed field]\label{thm:point}
For each characteristic-zero field $K$ and each $\varepsilon>0$,
there is $N_0(K,\varepsilon)$ such that the conclusion of
Theorem~\ref{thm:uniform} holds over $K$ for $N\ge N_0(K,\varepsilon)$.
\end{theorem}

\begin{proof}
Put $u=2^{\varepsilon/6}>1$. Since $d\le(h+1)^D$ by recording all
letter counts, we can fix $h\ge1$ large enough that $d\le u^h$.
Choose $\delta=u^h$ and then $t$ to meet \eqref{eq:rates}.
For $N=mh+r\ge h$, $0\le r<h$, apply Lemma~\ref{lem:grid} to each
coefficient tensor in Lemma~\ref{lem:tail}. Their asymptotic ranks
are at most that of $X$. Thus
\[
 R_K(X)\le D^h C (u^5)^N \alpha_K(X).
\]
For all sufficiently large $N$, the fixed factor $D^h C$ is at
most $u^N$. This gives the asserted exponent.
\end{proof}

\section{Extension of scalars and sums}\label{sec:extension}

We need two estimates for the passage from a collection of tensors
to rational generators. In each estimate we use the following
elementary fact. If $x,y\ge0$ and $x^n\le C y^n$ for all $n\ge1$,
then $x\le y$. This follows at $n=1$ when $y=0$ and from unbounded
growth of powers of $x/y$ if $x>y>0$.

For the spectral approach to asymptotic rank see Strassen \cite{Strassen}.
Over arbitrary fields the equality below also follows from spectral
duality and extension of spectral points \cite[Theorem 2.15 and Lemma 2.38(1)]{Zhou}.
We give a direct proof using one power at a time.

\begin{lemma}\label{lem:descent}
Extending scalars cannot increase rank or asymptotic rank. For any
extension $E/K$ and a tensor $X$ over $K$, we have
$\alpha_E(X)=\alpha_K(X)$.
\end{lemma}
\begin{proof}
Apply the field embedding to each decomposition, including those of
all powers. For the reverse inequality, first take a finite extension
$F/K$ of degree $e$. We claim
\[
             R_K(Y)\le e^k R_F(Y)
\]
for every $Y$ defined over $K$. Choose a $K$-basis of $F$ and a
$K$-linear functional $F\to K$ taking $1$ to $1$. In an $F$-decomposition
of $Y$, expand each local factor in the basis. For each of the $e^k$
tuples of basis indices, multiply the basis elements and the scalar
coefficient and apply the functional to this product. The resulting
$K$-decomposition recovers $Y$ since the functional fixes $K$.

For fixed $a\ge1$, let $A\subseteq E$ be the $K$-algebra
generated by all entries and coefficients of a shortest
$E$-decomposition of $X^{\boxtimes a}$. All decomposition
identities hold in $A$. Reduce modulo any maximal ideal of $A$.
The residue field $F$ is a finite extension of $K$ by Zariski's
lemma, and the same length suffices over $F$. Repeat the resulting
decomposition $n$ times over $F$ before projecting.
By local reindexing of the $an$ copies,
\[
    \alpha_K(X)^{an}\le R_K(X^{\boxtimes an})
       \le [F:K]^k R_E(X^{\boxtimes a})^n .
\]
The extension degree is independent of $n$. Thus
$\alpha_K(X)^a\le R_E(X^{\boxtimes a})$. Take the $a$th root
and the infimum over $a$.
\end{proof}

\begin{lemma}\label{lem:sum}
Let $z\ge1$. If $\alpha_K(X_j)\le z$ for $1\le j\le b$, then
\[
   \alpha_K\Big(\sum_{j=1}^b a_j X_j\Big)\le b z
   \qquad(a_j\in K).
\]
\end{lemma}
\begin{proof}
First suppose all the inequalities are strict.
Scalar multiplication preserves the strict inequality by applying
Lemma~\ref{lem:rank} to every power. Absorb the scalars.
Lemma~\ref{lem:geometric} gives $C_j\ge1$ with
$R_K(X_j^{\boxtimes m})\le C_j z^m$ for every $m\ge0$.
Expand the $n$th power of the sum into $b^n$ ordered terms.
For a given term, group its equal indices by permuting copies locally.
If index $j$ occurs $n_j$ times, the rank is at most
\[
   \prod_j R_K(X_j^{\boxtimes n_j})\le
      \Big(\prod_j C_j\Big)z^n .
\]
The rank of the whole power is at most $(\prod_j C_j)(bz)^n$.
Use the elementary fact above with the asymptotic rank of the sum.
For the general case, apply the strict case with $z+\xi$ and let
$\xi\downarrow0$.
\end{proof}

\section{A common rational subspace in characteristic zero}\label{sec:uniform}

Let $K$ have characteristic zero. Take $B$ to be the profiles of
words of length $N$ on $D$ joint letters. For $x\in K^B$, write $T(x)$ for its pullback by the profile
map. This is a linear isomorphism onto $P_N(K)$ by the word
description in Proposition~\ref{prop:coords} with one block.
In particular $\dim P_N(K)=|B|=\binom{D+N-1}{N}=p_N$.

Let $E=\overline{\mathbb Q}$. For $z\ge1$ form the space
\[
    W=\operatorname{span}_E S,\qquad
    S=\{x\in E^B:\alpha_E(T(x))<z\}.
\]
The strict inequality lets us certify membership in $S$ using
one finite power, whose exponent can depend on the input.

\begin{lemma}\label{lem:rows}
For $r=\dim W\le p_N$ there are profiles $b_1,\ldots,b_r$ and vectors
$Y_1,\ldots,Y_r\in\mathbb Q^B$ such that
\[
   x=\sum_{j=1}^r x(b_j)Y_j \quad(x\in W),
   \qquad \alpha_{\mathbb Q}(T(Y_j))\le r z .
\]
\end{lemma}
\begin{proof}
Choose a basis for the span of the coordinate functionals restricted
to $W$ from among those restrictions. Evaluation at the selected
profiles is injective on $W$ since the selected coordinates determine
all coordinates. There are at most $\dim W$ selected functionals,
so this evaluation is also surjective onto $E^r$.
Take the inverse images $Y_j$ of the coordinate vectors.

For every automorphism of $E$ over $\mathbb Q$, applying the
automorphism entrywise preserves $S$ by Lemma~\ref{lem:descent}
and hence preserves $W$. The selected coordinates of each $Y_j$
are fixed, so injectivity fixes $Y_j$ itself. The fixed field of
$\operatorname{Gal}(E/\mathbb Q)$ is $\mathbb Q$, proving rationality.
Choose a basis of $W$ from $S$. Each $Y_j$ is a combination of at
most $r$ such points, so Lemma~\ref{lem:sum} bounds the asymptotic
rank over $E$ by $r z$. Lemma~\ref{lem:descent} gives the claim
over $\mathbb Q$.
\end{proof}

\begin{lemma}\label{lem:specialize}
Let $K$ be any field of characteristic zero. Every $x\in K^B$ with
$\alpha_K(T(x))<z$ satisfies the same rational equations
\[
    x(b)=\sum_j x(b_j)Y_j(b)\qquad(b\in B).
\]
\end{lemma}
\begin{proof}
Choose $a\ge1$ and a decomposition of $T(x)^{\boxtimes a}$ of
length less than $z^a$. If an equation fails, denote the nonzero
difference of its two sides by $\Delta$. Let $R\subseteq K$ be the
$\mathbb Q$-algebra generated by the entries of $x$, all entries
and coefficients of the decomposition, and $\Delta^{-1}$.
It admits a $\mathbb Q$-algebra homomorphism to $E$. Indeed,
take a maximal ideal of $R$. Its residue field is a finite extension
of $\mathbb Q$ by Zariski's lemma and embeds in $E$.

Under this homomorphism the same decomposition identities hold.
Thus the specialized vector belongs to $S$ and satisfies the equation
by Lemma~\ref{lem:rows}. But $\Delta$ maps to a unit, a contradiction.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{cor:generators}]
Fix $\varepsilon>0$. For all sufficiently large $N$,
Theorem~\ref{thm:point} holds over $\mathbb Q$ with parameter
$\varepsilon/2$. Put $w=2^{\varepsilon N/2}$ and $z=wu$.
As $w>1$, Lemma~\ref{lem:specialize} applies to every vector with
asymptotic rank at most $u$. For each $j$, the tensor $T(Y_j)$
from Lemma~\ref{lem:rows} is invariant, so
\[
    R_{\mathbb Q}(T(Y_j))\le w p_N z.
\]
Take the union of the nonzero pure terms in rational decompositions
of all these tensors. This gives at most
$p_N^2 w^2 u=p_N^2 2^{\varepsilon N}u$ rational rank-one tensors,
and their $K$-span contains all required inputs.

To obtain a single sequence, let $c_N$ be the least positive integer
for which the assertion on generators holds at $N$ for every $u$.
Such an integer exists at every length. Use $z=u+1$ in the same
argument and the crude bound $D^N$ for the rank of each $T(Y_j)$.
Applying the large-$N$ estimate with $\varepsilon/2$ instead of
$\varepsilon$ gives $c_N\le\lceil 2^{\varepsilon N/2}\rceil
\le 2^{\varepsilon N}$ for all sufficiently large $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
For $X\ne0$, take $u=\alpha_K(X)\ge1$ in
Theorem~\ref{cor:generators}. The rank of $X$ over $K$ is bounded
by the size of the generating set. Since $p_N\le(N+1)^D$, both
$p_N^2$ and $c_N$ are at most $2^{\varepsilon N/2}$ for all
sufficiently large $N$. The threshold is independent of $K$ and $X$.
The zero tensor satisfies the bound as well.
\end{proof}

\section{Independent groups of positions}\label{sec:mixed}

Writing the shared indices of Section~\ref{sec:cost} in binary
gives products of fixed tensors with varying multiplicities.
Proposition~\ref{prop:fixedmix} suffices for these products.
Theorem~\ref{thm:mixed} also allows the tensors to vary in characteristic zero.

\begin{lemma}\label{lem:round}
Let $n_1,\ldots,n_b$ be nonnegative integers with
$\ell =\sum_i n_i>0$. For a positive integer $M$, set
\[
 p=\lfloor \ell /M\rfloor,\qquad v_i=\lfloor Mn_i/\ell \rfloor.
\]
Then $pv_i\le n_i$ for every $i$, and
\[
    M\sum_i(n_i-pv_i)\le b\ell+M^2.
\]
\end{lemma}
\begin{proof}
We have $Mp\le \ell $ and $\ell v_i\le Mn_i$.
Hence $Mpv_i\le Mn_i$, and summing the second inequality gives
$\sum_i v_i\le M$. Using the two other sides of the rounding bounds,
\[
  Mn_i<\ell (v_i+1),\qquad \ell <M(p+1),
\]
we obtain $M(n_i-pv_i)\le \ell +Mv_i$. Summing gives the result.
The argument includes $p=0$.
\end{proof}

Figure~\ref{fig:packing} shows how the same value of $p$ is used in
all rows, even when the rows have different multiplicities.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.9cm,y=.75cm]
  \foreach \i/\v/\r/\rowtotal in {1/3/2/11,2/2/1/7,3/1/1/4}{
    \node[left] at (0,-\i) {$n_{\i}=\rowtotal$};
    \foreach \j in {0,1,2}{
      \draw[fill=ink!10] (\j,-\i-.34) rectangle (\j+1,-\i+.34);
      \node at (\j+.5,-\i) {$\v$};
    }
    \draw[dashed] (3.1,-\i-.34) rectangle (4.1,-\i+.34);
    \node at (3.6,-\i) {$\r$};
  }
  \node at (1.5,-.18) {copies of the block ($p=3$)};
  \node at (3.6,-.18) {residue};
\end{tikzpicture}
\caption{An illustration with $(n_1,n_2,n_3)=(11,7,4)$ and $M=7$.
The first three columns each contain $(3,2,1)$. The dashed column
records the unused factors. Entries are counts.}
\label{fig:packing}
\end{figure}

\begin{theorem}[Independent permutations]\label{thm:mixed}
Fix $b$ formats on $k$ legs, with local index sets $I_{ji}$ for
format $j$ on leg $i$. Let $Y$ have local index sets
$\prod_{j=1}^b I_{ji}^{n_j}$ for nonnegative integers $n_j$, and
put $\ell=\sum_j n_j$. Suppose $Y$ is invariant under
$\prod_j S_{n_j}$, with each permutation acting simultaneously on
all legs within its own group of positions. For every
$\varepsilon>0$ there is $C\ge1$, depending only on the formats
and $\varepsilon$, such that for all $n_j$, all fields $K$ of
characteristic zero and all such $Y$,
\[
                  R_K(Y)\le C\,2^{\varepsilon\ell}\alpha_K(Y).
\]
In particular this holds for mixed products
$Y=\mathop{\boxtimes}\limits_{j=1}^b X_j^{\boxtimes n_j}$ even
when $K$ and the $X_j$ vary with the multiplicities.
\end{theorem}

\begin{proof}
Write $a=2^{\varepsilon/2}$. Choose an integer $\Delta\ge1$
bounding the number of entries in each format. Take $M\ge1$
with $\Delta^b\le a^M$. Use Lemma~\ref{lem:round} and let
$r_j=n_j-pv_j$. For $\ell=0$ take $p=0$ and $v_j=r_j=0$.

Fix the coordinates on the $r_j$ remaining positions in each group.
The other positions form $p$ blocks, each containing $v_j$ positions
of group $j$. Every permutation of the $p$ blocks acts within each
group, so the restricted tensor is invariant under that permutation.
The block format ranges over a finite list because $0\le v_j\le M$.
Thus Theorem~\ref{thm:uniform} with exponent $\varepsilon/2$
bounds the rank of each restriction by $C' a^p\alpha_K(Y)$.
Indeed restrictions do not increase asymptotic rank, and one
constant $C'$ handles the finitely many small lengths, including
$p=0$, by the coordinate bound and Lemma~\ref{lem:geometric}.

There are at most $\Delta^{\sum_j r_j}\le\Delta^M a^\ell$ choices
of the fixed coordinates, by Lemma~\ref{lem:round}. Restore the
corresponding indicators as in Lemma~\ref{lem:tail} and sum.
Since $p\le\ell$, we can take $C=C'\Delta^M$. The mixed product
has the required symmetry because permuting equal copies preserves
the product of their entries.
\end{proof}

\begin{proposition}[Fixed tensors]\label{prop:fixedmix}
Fix $k$-leg tensors $X_1,\ldots,X_b$ over any field $F$.
For every $\varepsilon>0$ there is $C\ge1$ such that for all
extensions $K/F$ and all integers $n_j\ge0$, the mixed product
$Y=\boxtimes_{j=1}^b X_j^{\boxtimes n_j}$ satisfies
$R_K(Y)\le C\,2^{\varepsilon\ell}\alpha_K(Y)$, where $\ell=\sum_j n_j$.
\end{proposition}
\begin{proof}
It suffices to work over $F$ by Lemma~\ref{lem:descent}.
Use the same rounding and let $Z$ be the product with multiplicities
$v_j$ and $U$ the product with multiplicities $r_j$. After local
reindexing $Y=Z^{\boxtimes p}\boxtimes U$. If $U=0$ the conclusion
holds. Otherwise fix a nonzero entry of $U$ and divide by its value,
recovering $Z^{\boxtimes p}$ by local operations. There are finitely
many possible tensors $Z$. For each nonzero $Z$, apply
Lemma~\ref{lem:geometric} with $z=a\alpha_F(Z)$ and use
Lemma~\ref{lem:power}. This gives
\[
 R_F(Z^{\boxtimes p})\le C' a^p\alpha_F(Z^{\boxtimes p})
                   \le C' a^p\alpha_F(Y)
\]
with a common $C'\ge1$. The estimate includes $p=0$ and $Z=0$
by direct inspection. Now $R_F(U)\le\Delta^M a^\ell$ as above.
Submultiplicativity of ordinary rank gives the claim. Neither
argument uses multiplicativity of asymptotic rank for distinct
tensors.
\end{proof}

\section{Words of prescribed content}\label{sec:content}

On leg $i$ let $\Omega_i$ be the set of words of length $N$ in an
alphabet of size $d_i$ with specified letter counts. The counts can
change with $N$. Write $X$ as a function on $\prod_i\Omega_i$.
Simultaneous permutations of positions act on this product. In this section and the next, $K$ has
characteristic zero and $X$ is invariant. Put $\alpha=\alpha_K(X)$.

\begin{lemma}\label{lem:emb}
Independent linear maps on the legs do not increase either rank
over any field.
Injective maps preserve both ranks. Extending the coefficients of
$X$ by zero outside the prescribed word sets preserves invariance.
\end{lemma}
\begin{proof}
For matrices $L_i$, the transformed coefficient at $y$ is
$\sum_x X(x)\prod_i L_i(y_i,x_i)$. On each pure summand this formula
simply transforms the individual vectors. On the $m$th power the
corresponding matrices are the $m$th tensor powers of $L_i$.
This gives both inequalities, and linear left inverses give equality
for injections. Zero extension corresponds to the inclusions of the
coordinate spaces. Each permutation of positions preserves the
letter counts, giving the last assertion.
\end{proof}

\begin{proposition}\label{prop:dense}
Fix the alphabet sizes and $c,\varepsilon>0$. For all sufficiently
large $N$, uniformly in $K$ and the prescribed counts,
\[
  \alpha\ge 2^{cN}\quad\Longrightarrow\quad R_K(X)\le\alpha^{1+\varepsilon}.
\]
\end{proposition}
\begin{proof}
Apply Theorem~\ref{thm:uniform} with exponent $c\varepsilon$ to
the zero extension and use Lemma~\ref{lem:emb}. The factor
$2^{c\varepsilon N}$ is at most $\alpha^\varepsilon$.
\end{proof}

For smaller $\alpha$ the following structural statement controls how
many positions a summand needs to inspect. A function on word tuples
\emph{depends only on} a set $S$ of positions if it has the same value
on any two tuples agreeing there on every leg.

\begin{theorem}[Locality]\label{thm:local}
For a field $K$ of characteristic zero, let $X\in V(\Omega,K)$
be invariant on words of prescribed contents. If
$\alpha_K(X)<2^r$ for a nonnegative integer $r$, then $X$ is a
linear combination of functions each depending on at most
$4r\sum_i d_i$ positions.
\end{theorem}

Let $W_i\subseteq K^{\Omega_i}$ be the span of the one-leg slices
of $X$ obtained by fixing the other words. Invariance makes $W_i$
stable under position permutations, since acting on leg $i$ has
the same effect as acting inversely on the other legs.

\begin{lemma}[Standard flattening bound]\label{lem:flatten}
For each $i$, $\dim W_i\le\alpha$.
\end{lemma}
\begin{proof}
In a shortest decomposition, the span of the leg-$i$ factors
contains every slice in the definition of $W_i$, so
$\dim W_i\le R_K(X)$.
Take $q=\dim W_i$ evaluation points on which $W_i$ restricts
isomorphically to $K^q$. Choose functions in $W_i$ whose evaluations
are the coordinate vectors. Their $m$-fold products on separate words
belong to the corresponding slice space of $X^{\boxtimes m}$,
by expanding each factor in actual slices. Evaluating on the product
grid gives the $q^m$ coordinate vectors. Thus
$q^m\le R_K(X^{\boxtimes m})$ for all $m\ge1$. Taking roots and
the infimum gives the claim. This argument applies to any finite
tensor format, without an invariance assumption.
\end{proof}

\begin{lemma}\label{lem:pins}
Let $\Omega$ be a prescribed-content word set on $d$ letters and let
$W\subseteq K^\Omega$ be stable under position permutations. If
$\dim W<2^r$, then $W$ is contained in the span $P$ of functions
depending on at most $t=4dr$ positions.
\end{lemma}
\begin{proof}
For $\sigma\in S_N$ put $w^\sigma(x)=w(x\circ\sigma)$.
Suppose $w\notin P$ and mark a set $S$ of at most $t$ positions.
Some transposition $\tau$ avoiding $S$ has $w-w^\tau\notin P$.
Indeed, otherwise $w-w^\sigma\in P$ for every $\sigma$ fixing $S$
pointwise. To see this, remove one moved position $a$ by multiplying
$\sigma$ on the left by $(a,\sigma(a))$ and use the stability of $P$.
The average of the translates under this stabilizer then agrees with
$w$ modulo $P$. It depends only on $S$ because two words agreeing
there have the same remaining letter counts and hence lie in the
same stabilizer orbit. This contradicts $w\notin P$. Here the group
order is invertible in $K$.

Starting with $w\in W\setminus P$, replace it by such a difference
and mark the two endpoints. Repeat until $2dr$ disjoint pairs have
been marked. The resulting function $v\in W\setminus P$ vanishes
whenever the letters on any marked pair agree. Each new difference
preserves the previous vanishings.

Choose $x$ with $v(x)\ne0$. Among the marked pairs choose $2r$
whose first endpoints carry the same letter at $x$. Write the
first $r$ pairs as $(a_j,b_j)$ and the first endpoints of the others
as $c_j$. For each binary string $u$ of length $r$ let $\sigma_u$
interchange $b_j$ and $c_j$ precisely when $u_j=1$.
For $u\ne z$, choose a differing bit $j$. Then
$x\circ\sigma_z\circ\sigma_u^{-1}$ agrees at $a_j,b_j$, as
Figure~\ref{fig:toggle} illustrates. Consequently the functions
$v^{\sigma_u^{-1}}/v(x)$ evaluated at $x\circ\sigma_z$ give the
identity matrix of size $2^r$. This contradicts the dimension bound.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.6cm,y=.7cm]
  \foreach \x/\lab in {0/a_j,1/b_j,2/c_j}{
    \node at (\x,1) {$\lab$};
    \draw (\x-.28,-.35) rectangle (\x+.28,.35);
    \draw (\x-.28,-2.35) rectangle (\x+.28,-1.65);
  }
  \node[left] at (-.45,0) {$x$};
  \node[left] at (-.45,-2) {$x\circ\sigma_z\circ\sigma_u^{-1}$};
  \foreach \x/\y/\lab in {0/0/A,1/0/B,2/0/A,0/-2/A,1/-2/A,2/-2/B}
    \node at (\x,\y) {$\lab$};
  \draw[->] (0,-.4) -- (0,-1.6);
  \draw[->] (1,-.4) -- (2,-1.6);
  \draw[->] (2,-.4) -- (1,-1.6);
  \draw[thick] (-.28,-2.55) -- (1.28,-2.55);
\end{tikzpicture}
\caption{One differing bit in the evaluation matrix.
The transposition moves the second copy of $A$ into the marked pair
(underlined), where the difference vanishes.}
\label{fig:toggle}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Apply Lemmas~\ref{lem:flatten} and~\ref{lem:pins} to each $W_i$.
Choose evaluation
points $c_j$ on leg $i$ and a basis $v_j$ with $v_j(c_h)=\delta_{jh}$.
Expand $X$ on this leg as the sum over $j$ of $v_j(x_i)$ times
the slice at $c_j$. Each slice still has its other one-leg spaces
contained in the corresponding $W_h$. Repeating on the remaining
legs expresses $X$ as a sum of products of one-leg functions.
After expanding each in its local tests, each product depends only
on the union of the selected position sets.
\end{proof}

Averaging in Lemma~\ref{lem:pins} used characteristic zero.
We record a separate consequence of the disjoint-pair argument
valid in every characteristic.

\begin{lemma}\label{lem:swap-vanishing}
Let $K$ be any field and let $r$ be a nonnegative integer. Suppose $X$ is invariant on words of prescribed
content, and each one-leg flattening has rank less than $2^r$.
Choose at least $2r\sum_i d_i$ disjoint pairs of positions and
specify a leg separately for each pair. Applying the differences
$1-\tau$ in any order gives zero, where $\tau$ exchanges the two
positions on the specified leg.
\end{lemma}
\begin{proof}
Some leg $i$ occurs at least $2rd_i$ times. Throughout the process
every slice on $i$ belongs to its original slice space. A swap on
another leg just selects another slice, and a swap on $i$ preserves
the space by simultaneous invariance. A difference on $i$ makes
the slice vanish whenever the letters in its pair agree. Later swaps
preserve this property by disjointness.

If a final slice $w$ is nonzero at a word $x$, choose $2r$ of these
pairs with a common first letter at $x$. Write $(a_j,b_j)$ for the
first $r$ pairs and $c_j$ for the first endpoints of the remaining
$r$. Independently exchange $b_j$ and $c_j$. The resulting translates
of $w$, evaluated on the corresponding translates of $x$, give a
diagonal matrix with diagonal $w(x)$. Indeed any mismatch equalizes
the letters of an original pair. The slice space then has dimension
at least $2^r$, a contradiction.
\end{proof}

\section{An incidence expansion}\label{sec:incidence}

We now turn locality into a sum of explicit invariant tensors.

\begin{definition}\label{def:request}
Fix a reference letter $z_i\in I_i$ on each leg. A request of type
$\gamma\in\mathcal A=\prod_i I_i$ asks for $\gamma_i$ on each leg in
$A_\gamma=\{i:\gamma_i\ne z_i\}$, its participants.
It imposes no condition on other legs.

For $m\in\mathbb N^{\mathcal A}$ take $m_\gamma$ labelled requests of
each type $\gamma$. Let $J_m$ be their label set and
$|m|=\sum_\gamma m_\gamma$ the number of requests.
Define $D_m(x)$ to count in $K$ the assignments of a position to
each label at which its request holds. Requests sharing a leg need
distinct positions. Those with disjoint participant sets may share
a position. Call $m$ feasible if some tuple of words
$x\in\prod_i\Omega_i$ admits an assignment.
\end{definition}

\begin{theorem}\label{thm:incidence}
Let $K$ have characteristic zero and let $X\in V(\Omega,K)$
be invariant on words of prescribed contents. Suppose
$\alpha_K(X)<2^r$ for a nonnegative integer $r$. For every choice
of reference letters $z_i$, there is a finite set $S\subseteq\mathbb N^{\mathcal A}$
of feasible vectors with at least two participants per request and
coefficients $c_m\in K\setminus\{0\}$ such that
\[
 X=\sum_{m\in S} c_m D_m,\qquad
 |m|\le 4r\sum_i d_i\quad(m\in S).
\]
\end{theorem}
\begin{proof}
Let $u=4r\sum_i d_i$. By Theorem~\ref{thm:local}, it suffices to
expand the averages under simultaneous permutations of functions
depending on at most $\min(u,N)$ positions. At any one leg and position,
the indicator of the reference letter is one minus the sum of the
indicators of the other letters. Expanding point indicators with
this identity, we need only consider products of requests at fixed
distinct positions. Each selected position contributes one request,
possibly empty.

For a list of $\ell$ labelled requests, let $F$ count assignments
with all $\ell$ positions distinct. The sum over the permutations
of the fixed-position test is a scalar multiple of $F$. To see this,
start with any injection of the labels into the positions. All such
injections are related by permutations. Summing over both injections
and permutations thus gives the number of injections times the
permutation sum on one injection, and also $N!F$. The number of
injections is positive since $\ell\le N$.

Now allow coincidences on disjoint participant sets and subtract
$F$ from the resulting count. The difference is a sum of indicator
functions, one for each noninjective placement in which labels at
the same position have disjoint participant sets. For each such
placement, merge the requests at each occupied position into a
single request. This keeps the same test on word tuples and leaves
strictly fewer than $\ell$ labels. Average these tests over
permutations. The sum of their averages equals the original
difference since both counts are invariant. Each average is a
multiple of an all-distinct count with fewer labels, so induction
on $\ell$ expresses $F$ as a linear combination of the $D_m$.

An empty request contributes a factor of $N$. Suppose a request
involves only leg $i$ and asks for $a$. For any admissible placement
of the remaining labels, its available positions are the occurrences
of $a$ on leg $i$ except those already used by requests for that same
letter on that leg. The latter positions are distinct. The resulting
factor is constant because the content is fixed. Deleting these
requests, collecting equal types by relabelling and discarding zero
terms proves the assertion.
\end{proof}

\section{Rank cost of the incidence tensors}\label{sec:cost}

In this section and the next the field is arbitrary, unless
specified otherwise. We consider only requests with at least two
participants.

\begin{definition}\label{def:sets}
Let $E_m(x)$ count the same assignments up to permutations of the
labels within each type. Equivalently we choose a set of $m_\gamma$
positions for each type $\gamma$. These sets must be disjoint for
types with a common participant. The count is invariant under
simultaneous position permutations. Each legal assignment uses distinct
positions within a type, so every choice of sets has precisely
$f_m=\prod_\gamma m_\gamma!$ labellings. Thus $D_m=f_m E_m$ over every
field. The definition of $E_m$ involves no division in $K$.
\end{definition}

\begin{definition}\label{def:shared}
Fix a positive integer $q$ (the width) and a dummy value $d_0\in[q]$. On each leg use
the coordinate set $[q]^{J_m}$, with one slot per label. For
$y\in[q]^{J_m}$ let $v_i(y)_j$ equal $y_j$ if leg $i$ participates
in request $j$ and $d_0$ otherwise. With $e_v$ denoting a coordinate
vector, put
\[
             G_m(q)=\sum_{y\in[q]^{J_m}}\bigotimes_{i=1}^k e_{v_i(y)}.
\]
\end{definition}
Thus each request shares one independent index among its
participants. Equivalently $G_m(q)$ is the Kronecker product over
the labels of the tensors $\sum_{y=1}^q\bigotimes_i e_{v_i(y)}$
for their individual slots. In hypergraph language a label gives
one hyperedge on its participating legs.
See \cite{CVZ} for graph tensors and \cite[Lemma 2.31]{Zhou} for
weighted hypergraphs. In Bharadwaj's disjoint-triples problem
\cite[Theorem 4.1]{Bharadwaj}, the exponent is a maximum over
patterns of pairwise and triple sharing, with no triple sharing in
characteristic two. Here we keep the ranks
of $G_m(q)$ as parameters.

\begin{proposition}\label{prop:chunks}
Fix $m$ with at least two participants per request. For every field
$K$, if $N\le Hq$ with $H,q$ positive integers, then
\[
  T(E_m)\le 2^{DH+|m|} T(G_m(q))
  \qquad(T=R_K,\alpha_K).
\]
\end{proposition}
\begin{proof}
Encode the positions injectively by pairs in $[H]\times[q]$.
For each type record the multiset of first digits and fix a list
representing it. For each position set choose an ordering of its
pairs matching this list. The list and the sequence of second digits
recover the set. All participating legs use the same ordering,
including the same choices for repeated first digits.

Fix the first-digit multisets. For each participating type a leg
sees the entire sequence of second digits on the corresponding slots
of $G_m(q)$. The leg checks that the sequence is the chosen encoding
of some set with the specified first digits. It also checks the
prescribed letters and disjointness of the sets it sees. Taking
these tests as local matrix entries counts each admissible choice once,
since every type is tested by a participant. Thus each family of
first-digit multisets gives a local image of $G_m(q)$. There are at most
\[
 \prod_{\gamma\in\mathcal A}\binom{H+m_\gamma-1}{m_\gamma}
 \le 2^{DH+|m|}
\]
such families. Apply Lemmas~\ref{lem:emb} and~\ref{lem:sum}.
The same bound for $D_m$ follows by scalar multiplication.
\end{proof}

\begin{proposition}\label{prop:graph}
For all fields $K$, all multiplicities $m$ with at least two
participants per request and all positive integers $q$,
\[
 q^{2|m|/k}\le\alpha_K(G_m(q))\le R_K(G_m(q))\le q^{|m|}.
\]
For fixed $q$ and $m'\le m$ coordinatewise, both ranks of
$G_{m'}(q)$ are at most the corresponding ranks of $G_m(q)$.
Fix a characteristic. For every $\eta>0$ there is a constant
$C_\eta\ge1$ depending only on $\eta$, that characteristic, $k$
and the alphabet sizes, such that for $q=2^t$, $t\ge0$,
\[
 R_K(G_m(2^t))\le C_\eta\,2^{\eta t|m|}\alpha_K(G_m(2^t)).
\]
\end{proposition}
\begin{proof}
The defining sum gives the ordinary rank upper bound.
Let $s_i$ count slots involving leg $i$. In the flattening across
that leg, all $q^{s_i}$ participating tuples give coordinate vectors
as slices. Indeed, fix all other indices consistently with the
desired tuple. Every slot has a participant other than $i$, so this
fixes every shared index. Multiply the bounds of
Lemma~\ref{lem:flatten} and use $\sum_i s_i\ge2|m|$. Fixing a slot
to $d_0$ on all legs selects the single value $y_j=d_0$, so deleting
the slot is a restriction.

For the last assertion identify $[2^t]$ with the binary strings of
length $t$, taking $d_0$ to the all-zero string. The agreement test on a slot splits
into $t$ independent agreement tests on bits. After reordering the
coordinates this is precisely the mixed product of the binary
single-slot tensors with multiplicities $tm_\gamma$. Each
binary tensor has entries in the prime field, and for fixed
alphabets there are finitely many choices of reference letters.
Apply Proposition~\ref{prop:fixedmix} over that prime field,
taking the largest constant. In characteristic zero one can also
apply Theorem~\ref{thm:mixed} directly.
\end{proof}

\section{Extracting shared indices}\label{sec:extract}

To obtain lower bounds we recover $G_m(q)$ for maximal $m$ from
a sum of incidence tensors with overlapping supports. We separate
them by local signed sums. On each leg $i$ take a
reference letter $z_i$ occurring at least $\lfloor N/d_i\rfloor$
times, possible by the pigeonhole principle. Put
\[
 d_\Sigma=\sum_i d_i,\qquad B=2^k d_\Sigma.
\]
Let $u$ be a nonnegative integer bounding the number of requests per term.
For $u>0$, extraction requires $Buq\le N$, while
Proposition~\ref{prop:chunks} with $H=2Bu$ needs $N\le2Buq$.

\begin{proposition}[Extraction and uniqueness]\label{prop:extract}
Let $K$ be any field. Fix the prescribed contents and the frequent
reference letters above, and let $S$ be a nonempty finite set of
feasible multiplicity vectors $a$ with $|a|\le u$ and at least two
participants per request. For $X=\sum_{a\in S}c_a E_a$ with
$c_a\ne0$ and every positive integer $q$ with $Buq\le N$, each
coordinatewise maximal $m\in S$ admits local linear maps with
product $F_m$ such that $F_m(X)=c_mG_m(q)$. Thus
\[
    R_K(G_a(q))\le R_K(X),\qquad
    \alpha_K(G_a(q))\le\alpha_K(X)\qquad(a\in S).
\]
When $Bu\le N$, the $E_a$ indexed by all such feasible vectors are
linearly independent. In characteristic zero so are the $D_a$.
\end{proposition}

\begin{proof}
First take $m$ maximal in $S$ in the coordinatewise order.
Write $J=J_m$ and denote by $\gamma(j)$ and $A_j$ the type and
participants of label $j$. For each $j$ choose a distinguished
participant $\ell_j$ and set $O_j=A_j\setminus\{\ell_j\}$.

\emph{Word choices.}
Reserve a disjoint set of positions for each $j\in J$, indexed by
\[
       (y,b)\in [q]\times\{0,1\}^k.
\]
Call this set domain $j$. Together the domains occupy at most
$u q 2^k\le\lfloor N/d_i\rfloor$ positions for every $i$.
On leg $i$ place $\gamma(j)_i$ at a chosen point
$(y_{ij},b_{ij})$ of domain $j$ and put $z_i$ everywhere else
in the domain. For $i\notin A_j$ the entire domain thus carries $z_i$.
Fill the exterior once and for all on each leg to achieve the
prescribed counts. Indeed, feasibility supplies the required
nonreference letters on distinct positions of each leg, and there
are enough reference letters even to fill the entire union of the
domains. Changing a chosen point amounts to a swap within its domain.

\emph{Local operations.}
Keep $y_{ij}$ as output indices. The signed sum cancels contributions
unless each domain $j$ has a single request covering all of $A_j$.
On leg $i$ sum the input entries at these words over bit sets
$b_{ij}\subseteq[k]$ as follows.
\begin{itemize}\setlength{\itemsep}{1pt}
\item Every $b_{ij}$ must be contained in $O_j$. For $i\in O_j$
require $i\in b_{ij}$.
\item For $i\notin A_j$ require $y_{ij}=d_0$ and $b_{ij}=O_j$.
\item On leg $\ell_j$ multiply by
$(-1)^{|O_j\setminus b_{\ell_j j}|}$.
\end{itemize}
Other choices have weight zero. Tests and weights factor over legs,
giving a product $F_m$ of linear maps. Work first over $\mathbb Q$.

\emph{Grouping the placements.}
Evaluate $F_m$ on $D_{m'}$ for $m'\in S$. For each label of $m'$
record a tag, either the exact exterior position it occupies or the
domain it uses. An exterior tag must carry the requested letters.
A request tagged $j$ must be a subrequest of $\gamma(j)$, with its
participants in $A_j$ and the same letters there. Indeed, the
chosen point is the only possible location of a nonreference
letter in that domain on a given leg. Thus labels with the same tag
must have disjoint participant sets.

For each request tagged $j$, the pairs $(y_{ij},b_{ij})$ must agree
among its participants. This remaining test suffices and forces one
placement since every request has a participant. Separate requests
may use different points in the same domain. Sum first over tags
and then over bits satisfying these tests.

\emph{Cancellation.}
Suppose some domain $j$ lacks a single request covering all of $A_j$.
If a request tagged $j$ involves $\ell_j$, let $T$ be its participant
set. Otherwise let $T=\{\ell_j\}$. Choose $h\in A_j\setminus T$.
We have $h\in O_j$ and $T\subseteq A_j$. Toggle bit $h$ of $b_{ij}$
for all $i\in T$, as illustrated in Figure~\ref{fig:cancel}.
This changes no mandatory bit on any such leg. Each agreement
test in domain $j$ sees either a simultaneous toggle on all its
legs or no change. The involution reverses the sign on $\ell_j$,
so this tagging contributes zero.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.64cm,y=0.54cm,font=\small]
\foreach \a/\b/\c in {0/0/{$-$},10/1/{$+$}} {
  \begin{scope}[xshift=\a*0.64cm]
    \fill[ink!12] (0.5,-1.5) rectangle (1.5,-2.5);
    \fill[ink!12] (0.5,-3.5) rectangle (1.5,-4.5);
    \draw[thin] (0.5,-0.5) rectangle (4.5,-4.5);
    \foreach \r in {1,2,3,4} {
      \node at (\r,0) {$\r$};
      \node[anchor=east] at (0.1,-\r) {$b_{\r j}$};
    }
    \foreach \r in {1,3} {
      \foreach \i/\v in {1/1,2/0,3/1,4/0} \node at (\i,-\r) {$\v$};
    }
    \foreach \r in {2,4} {
      \node at (1,-\r) {$\mathbf{\b}$};
      \foreach \i/\v in {2/1,3/1,4/0} \node at (\i,-\r) {$\v$};
    }
    \node at (2.5,-5.15) {sign \c};
  \end{scope}
}
\draw[->,thick] (5.2,-2.55) -- (7.95,-2.55)
  node[midway,above] {$h=1$};
\end{tikzpicture}
\caption{Cancellation with $\ell_j=4$. The requests $\{1,3\}$ and
$T=\{2,4\}$ cover all four legs only together. Columns index bits.
Toggling the shaded entries preserves agreement within each request
and reverses the sign.}
\label{fig:cancel}
\end{figure}

\emph{Surviving tags.}
Each domain now contains a full request of its prescribed type.
These are distinct labels of $m'$, so $m\le m'$ coordinatewise.
Maximality forces $m'=m$. The full requests exhaust the labels,
and the tags give a type-preserving bijection onto the domains.
Such a tagging exists by assigning each label to its own domain.

In each domain the participants must have equal $y_{ij}$ and
equal bit sets. The common bit set must contain every $i\in O_j$,
so it equals $O_j$. The other legs have their forced dummy
coordinates and bit sets. This unique bit choice has weight one.
Each surviving tagging thus contributes exactly $G_m(q)$.
The type-preserving bijections number exactly
$f_m=\prod_\gamma m_\gamma!$. Thus over $\mathbb Q$ we have
\[
 F_m(D_m)=f_m G_m(q),\qquad F_m(D_a)=0\quad (m\not\le a).
\]
Dividing by the respective factorial products in $\mathbb Q$ gives
$F_m(E_m)=G_m(q)$ and $F_m(E_a)=0$ for $m\not\le a$. Every
coordinate on each side is an integer, since the maps use only
signed sums and the entries are counts. The identities therefore
hold in $\mathbb Z$ and pass to every field, even if $f_m$ maps
to zero. Maximality gives $F_m(X)=c_mG_m(q)$.
Rescale and use Lemma~\ref{lem:emb}. Every term lies below a
maximal one, so Proposition~\ref{prop:graph} gives the two bounds.
Finally apply the same argument at $q=1$ to any putative
nontrivial relation. Its image at a maximal term is nonzero.
In characteristic zero the factorial products are invertible.
\end{proof}

\begin{theorem}[Ranks of incidence expansions]\label{thm:leading}
Let $K$ be any field and consider the expansion in
Proposition~\ref{prop:extract}. Suppose $u>0$ and $Buq\le N\le2Buq$.
For $C_0=D(1+2B)+1$ and either $T=R_K$ or $T=\alpha_K$ we have
\[
 \max_{m\in S} T(G_m(q))\le T(X)
           \le 2^{C_0u}\max_{m\in S} T(G_m(q)).
\]
For $q=2^t$ put $\lambda=\max_{m\in S}\alpha_K(G_m(2))$.
Then
\[
 \lambda^t\le\alpha_K(X)\le2^{C_0u}\lambda^t,\qquad
 R_K(X)\le 2^{C_0u} C_\eta\,2^{\eta tu}\lambda^t
\]
for every $\eta>0$, with $C_\eta$ common to all fields of one
fixed characteristic and all such expansions.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:extract} gives the lower bound. For the upper
bound take $H=2Bu$ in Proposition~\ref{prop:chunks} and use
$|S|\le(u+1)^{D}\le 2^{uD}$. For asymptotic rank use
Lemma~\ref{lem:sum} with the common upper bound for the summands.
The tensor $G_m(2)$ has asymptotic rank at least one. For binary
widths, reindexing and Lemma~\ref{lem:power} give
$\alpha_K(G_m(2^t))=\alpha_K(G_m(2))^t$, including $t=0$ by direct
inspection. Choose $b\in S$ maximizing $R_K(G_b(q))$.
Apply Proposition~\ref{prop:graph} to $G_b(q)$ and use
$\alpha_K(G_b(2))\le\lambda$.
\end{proof}

The first estimate takes separate maxima. For bounded $u$ the largest
$R_K(G_m(q))$ determines $R_K(X)$ up to a constant factor.

When $u=\max_{m\in S}|m|$, Proposition~\ref{prop:graph} gives
$2u/k\le\log_2\lambda\le u$. For the lower bound use a term of
length $u$, and for the upper bound use $|m|\le u$ for every term.

\begin{corollary}[Leading terms]\label{cor:errors}
For $X=\sum_{m\in S}c_m E_m$ as in Proposition~\ref{prop:extract},
suppose $u=\max_{m\in S}|m|>0$ and $Bu\le N$. Take the largest power of two
$q=2^t$ with $Buq\le N$. Put $\beta=\max_{m\in S}\log_2\alpha_K(G_m(2))$,
$x=\log_2(N/u)$ and $C_1=C_0+\log_2(2B)$. With the constants
of Theorem~\ref{thm:leading}, for every $\eta>0$ we have
\[
 \begin{aligned}
 |\log_2\alpha_K(X)-\beta x|&\le C_1u,\\
 |\log_2 R_K(X)-\beta x|&\le C_1u+\log_2 C_\eta+\eta ux .
 \end{aligned}
\]
Consequently, for $u=o(N)$ and fixed characteristic the errors are
$O(u)$ and $o(u\log(N/u))$, respectively.
\end{corollary}
\begin{proof}
Width one is available since $Bu\le N$. By maximality $N<2Buq$,
so $t\le x\le t+\log_2(2B)$. Since $\beta=\log_2\lambda\le u$,
replacing $\beta t$ by $\beta x$ costs at most $u\log_2(2B)$.
Take logarithms in Theorem~\ref{thm:leading} and use $\alpha_K(X)\le R_K(X)$.
For any $\varepsilon>0$ take $\eta=\varepsilon/2$.
The second bound is at most $\varepsilon ux$ once
$x\ge 2(C_1+\log_2 C_\eta)/\varepsilon$, since $u\ge1$.
\end{proof}

These conclusions require the expansion. The existence theorem
for all low-rank invariant inputs in Section~\ref{sec:incidence}
uses characteristic zero.

\begin{corollary}\label{cor:poly-support}
Fix $k,d_i$ and a nonnegative integer $s$. For all sufficiently large
$N$, uniformly over characteristic-zero fields, every invariant tensor
of prescribed content with $\alpha_K(X)\le N^s$ has an expansion
in the $E_m$ with $|m|\le ks$. This holds for each choice of reference
letters occurring at least $\lfloor N/d_i\rfloor$ times.
\end{corollary}
\begin{proof}
Write $4^j\le N<4^{j+1}$ and take $r=2(j+1)s+1$, $q=2^{j+1}$.
Then $\alpha_K(X)<2^r$ and $N\le q^2$.
The incidence expansion and $D_m=f_m E_m$ yield a support with
$|m|\le u=4r\sum_i d_i$. For large $j$ we have $Buq\le4^j$.
Indeed $r\le (4s+1)j$ and $j^2\le 2^j$ for $j\ge4$ by induction.
Extraction and the one-leg flattening bounds give, for every
supported $m$,
\[
 q^{2|m|}\le \alpha_K(G_m(q))^k
 \le\alpha_K(X)^k\le N^{sk}\le q^{2sk}.
\]
Since $q>1$, this proves the bound.
\end{proof}

Fix $k$, a field and finitely many edge types with at least two participants each.
The values of $\log_2\alpha_K(G_m(2))$, hence also of $\beta$ in
Corollary~\ref{cor:errors}, form a locally finite set. An upper bound $A$
gives $2^{2|m|}\le 2^{kA}$, leaving finitely many multiplicity vectors
and choices of participant sets.

\section{Relative comparison on word modules}\label{sec:relative}

\begin{proof}[Proof of Theorem~\ref{thm:relative}]
The zero tensor is immediate. Assume $X\ne0$ and write
$\alpha=\alpha_K(X)\ge1$. The width needed to absorb the expansion
cost determines when to switch to Proposition~\ref{prop:dense}.
First consider an expansion with $u=\max_{m\in S}|m|>0$ and $q=2^t$ such that
\[
               Buq\le N\le 2Buq.
\]
Set $\eta=\varepsilon/(2k)$, take $C=C_\eta\ge1$ from
Proposition~\ref{prop:graph} and use $C_0$ from Theorem~\ref{thm:leading}.
Since we are in characteristic zero, the expansion in $D_m$
is equivalent to one in $E_m$ with the same support.
Theorem~\ref{thm:leading} gives
\[
  R_K(X)\le 2^{C_0u} C\,2^{\eta t u}\alpha.
\]
A term with $|m|=u$ gives $2^{tu}\le\alpha^k$ by
Propositions~\ref{prop:graph} and~\ref{prop:extract}.
Choose an integer $t_0\ge0$ such that
$2^{C_0} C\le 2^{\eta t_0}$. If $t\ge t_0$, then
$2^{C_0u}C\le (2^{C_0} C)^u\le 2^{\eta t u}$ and hence
\[
            R_K(X)\le 2^{2\eta t u}\alpha
                     \le\alpha^{1+2k\eta}=\alpha^{1+\varepsilon}.
\]

It remains to arrange this width or to use
Proposition~\ref{prop:dense}. Put $T=4B d_\Sigma 2^{t_0}$.
Take $N_0$ at least $T$ and at least the threshold in that
proposition with $c=1/(2T)$. Choose $r\ge0$ integral with
$2^r\le\alpha<2^{r+1}$. If $N<T(r+1)$, then $r\ge1$ and
$N/(2T)\le r$. The dense case applies.

Otherwise use Theorem~\ref{thm:incidence} with parameter $r+1$,
using the reference letters chosen in Section~\ref{sec:extract}. We have
$u\le 4d_\Sigma(r+1)$. If $u=0$, the empty request list has one
placement and the tensor is constant, of rank at most one.
If $u>0$, then $Bu2^{t_0}\le T(r+1)\le N$. Take $t$ largest with
$Bu2^t\le N$. This gives the desired width and proves the estimate.

For subspaces, apply the result after the inclusions on the legs.
Lemma~\ref{lem:emb} gives equality of both ranks with those before
the inclusions.
\end{proof}

\section{Ordering a common basis}\label{sec:bases}

A common generating set chosen separately at each threshold may
waste many terms if we put the sets in sequence. We reduce that
cost in two steps. First, the dimension used in rational descent
can be bounded in terms of the logarithm of the threshold. Second,
for each fixed upper bound on the thresholds, a single term
suffices once $N$ is large enough.

\begin{lemma}\label{lem:small}
Fix contents and a nonnegative integer $j$. Put
$P(j)=(1+4d_\Sigma j)^D$. One can choose at most $P(j)$ invariant
tensors $Y_a$ over $\mathbb Q$, each satisfying
$\alpha_{\mathbb Q}(Y_a)\le P(j)2^j$, whose span after extension
to $K$ contains all invariant $X\in V(\Omega,K)$ with
$\alpha_K(X)<2^j$, simultaneously over all fields of characteristic zero.
\end{lemma}
\begin{proof}
Work first over $E=\overline{\mathbb Q}$. The span $W$ of these
inputs has dimension at most $P(j)$ by Theorem~\ref{thm:incidence}.
Indeed, each of the $D$ multiplicities lies between $0$ and
$4d_\Sigma j$. No independence assertion is needed.

Repeat the coordinate selection in Lemma~\ref{lem:rows}, now on
the full array of entries in $\prod_i\Omega_i$. The set we span is
stable under all automorphisms over $\mathbb Q$, so the resulting
$\dim W$ vectors are rational. They are invariant since they belong
to $W$. The same sum bound and scalar descent give the stated
bound on their asymptotic ranks. Finally specialize a power
decomposition as in Lemma~\ref{lem:specialize}, adjoining all entries
and the inverse of any putative nonzero discrepancy in a coordinate
equation. Invariance consists of equalities of entries, so it too
survives specialization. This proves the common spanning property.
\end{proof}

\begin{lemma}\label{lem:constant}
For each fixed integer $j\ge0$, all invariant inputs of prescribed
contents with $\alpha_K(X)<2^j$ are constant arrays for sufficiently
large $N$, uniformly over the contents and fields of characteristic zero.
\end{lemma}
\begin{proof}
In Theorem~\ref{thm:incidence} take frequent reference letters.
Every term has $|m|\le4d_\Sigma j$. Thus for large $N$ we can
use the fixed width $q=2^{kj}$ in Proposition~\ref{prop:extract}.
A term with $|m|>0$ would give $\alpha_K(X)\ge q^{1/k}=2^j$ by
Proposition~\ref{prop:graph}. The empty list gives the constant
array $1$.
\end{proof}

\begin{lemma}\label{lem:layers}
Fix $\varepsilon>0$. There is an integer $r_0\ge1$ such that for
all sufficiently large $N$ and all choices of contents there are
nested finite sets $S_0\subseteq S_1\subseteq\cdots$ of rational
rank-one tensors on these word sets. Put $b(r)=0$ for $r<r_0$
and $b(r)=r+1$ otherwise. For every integer $r\ge0$,
\[
 |S_{b(r)}|\le(2^r)^{1+\varepsilon},\qquad
 \alpha_K(X)<2^{r+1}\ \Longrightarrow\
     X\in\operatorname{span}_K S_{b(r)}
\]
for every invariant $X$ over every field $K$ of characteristic zero.
\end{lemma}
\begin{proof}
Take $\eta=\min(1,\varepsilon/4)$ and choose $r_0$ so that
\[
               2(r+2)P(r+1)\le(2^r)^\eta\qquad(r\ge r_0).
\]
This is possible since $P$ is polynomial. Take $N$ large enough for
Theorem~\ref{thm:relative} with exponent $\eta$ and for
Lemma~\ref{lem:constant} with $j=r_0$.

Start with $S_0$ consisting of the all-ones array. For $j\ge1$
apply Lemma~\ref{lem:small} at threshold $2^j$. Decompose the
resulting $Y_a$ over $\mathbb Q$ using Theorem~\ref{thm:relative}
and add all their nonzero rank-one terms to $S_{j-1}$ to form $S_j$.
This adds at most $P(j)(P(j)2^j)^{1+\eta}$ terms. The spanning
assertion follows, including the small thresholds by constancy.
For $r\ge r_0$ put $x=2^r$. By monotonicity of the bound on additions,
\[
 \begin{aligned}
 |S_{r+1}|&\le(r+2)P(r+1)\big(P(r+1)2^{r+1}\big)^{1+\eta}\\
           &\le x^{\eta+(1+\eta)^2}\le x^{1+\varepsilon},
 \end{aligned}
\]
where $3\eta+\eta^2\le4\eta$. The bound at $S_0$ is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bases}]
Fix $\varepsilon>0$. Apply Lemma~\ref{lem:layers} to each content tuple.
For full words, take the union of the zero extensions at each stage.
This preserves rank one by Lemma~\ref{lem:emb} and costs a factor at most
$L_N$. Restriction preserves invariance and cannot increase asymptotic
rank, so one stage covers all restrictions. Their zero extensions sum to the input.

In either setting, with ambient dimension $M$, scan the sets in
order from $S_0$ to $S_M$. Keep a term precisely when it is
independent over $\mathbb Q$ of the preceding terms. Complete the
list to a basis using pure coordinate tensors. After each stage the
retained prefix spans the entire set at that stage, also after
extending scalars. For a nonzero input take $2^r\le\alpha<2^{r+1}$.
Since $2^r\le R_K(X)\le M$ and $r<2^r$, we have $b(r)\le M$.
The stage $b(r)$ therefore suffices and has the required cost with
exponent $1+\varepsilon$. The zero input uses the empty prefix.
The inverse of the rational basis matrix gives fixed linear forms
for the coordinates, which extend to every $K$ and vanish beyond
the indicated prefix.

For $s=0,1,\ldots$ take $\varepsilon=1/(s+1)$. Lemma~\ref{lem:layers}
gives a threshold $N_s$ uniform over all contents. At each $N$ use
the basis for the largest $s\le N$ with $N_s\le N$ and set
$\delta_N=1/(s+1)$. If none exists, set $\delta_N=1$.
Every fixed $s$ is eventually eligible, hence $\delta_N\to0$.

For full words at $\alpha\le1$ the first $L_N$ terms suffice.
The $L_N$ content indicators are invariant pure tensors of asymptotic
rank one. Their disjoint nonempty supports give linear independence,
proving the lower bound.
\end{proof}

\begin{example}[Why prescribed contents matter]\label{ex:w}
Let $e_0,e_1$ be the coordinate vectors of the constant binary words of length $N\ge1$.
In characteristic zero take the classical $W$ tensor
\[
  W=e_1\otimes e_0\otimes e_0+e_0\otimes e_1\otimes e_0+
       e_0\otimes e_0\otimes e_1.
\]
Every word used here is fixed by the permutations. Lemma~\ref{lem:emb}
allows us to work in the two-dimensional spaces on these vectors.
The two slices on the first leg are
\[
 S_0=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 S_1=\begin{pmatrix}1&0\\0&0\end{pmatrix}.
\]
If $W$ had rank at most two, we could write $S_0=aP+bQ$ and
$S_1=cP+dQ$ with $P,Q$ of rank at most one. Then $cS_0-aS_1$
has rank at most one, so its determinant $-c^2$ vanishes. Likewise
$d=0$, contradicting $S_1\ne0$. Thus $R_K(W)=3$.

The flattening gives $\alpha_K(W)\ge2$. For $t\ne0$ the tensor
\[
        \frac{(e_0+t e_1)^{\otimes3}-e_0^{\otimes3}}{t}
\]
has rank at most two and extends to a quadratic polynomial with
constant term $W$. Its $n$th Kronecker power has degree at most $2n$.
Interpolation at $2n+1$ distinct nonzero points gives
$R_K(W^{\boxtimes n})\le(2n+1)2^n$. Taking roots gives
$\alpha_K(W)=2$, so $R_K(W)>\alpha_K(W)^{3/2}$.
\end{example}

\section*{Formal proofs}

{\small\raggedright
The Lean proofs are available at \url{https://github.com/ixixi/invariant-tensor-rank}
(commit \texttt{dabe3418d0d8}).
The sources use Lean 4.35.0 and Mathlib \texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}.
Run \mbox{\texttt{lake build}} and \mbox{\texttt{lake env lean checks/Verify.lean}} to list
declarations and axiom dependencies (\texttt{propext}, \texttt{Classical.choice},
\texttt{Quot.sound}). Fields and value groups range over arbitrary fixed universes.
Table~\ref{tab:formal} lists selected declarations for the numbered results. For Corollary~\ref{cor:errors}
we verify the maximal dyadic width, both log bounds, the cutoff for each
$\varepsilon$ and the asymptotic estimates. A separate proof via valuations along lines gives finite selection
over infinite fields without the bounds on $|F|$.\par}

\begin{table}[!t]
\centering\footnotesize\renewcommand{\arraystretch}{0.95}
\caption{Selected declarations in the namespace
\texttt{InvariantTensorRank}.}
\label{tab:formal}
\begin{tabular}{@{}ll@{}}
\hline
Statement & Lean declarations\\
\hline
Theorem~\ref{thm:bases} & \texttt{ordered\_content}, \texttt{ordered\_words}\\
Theorem~\ref{thm:bases}, coordinates & \texttt{ordered\_transfer}, \texttt{prefix\_coordinates}\\
Theorem~\ref{thm:bases}, threshold one & \texttt{word\_lower}, \texttt{word\_optimal}\\
Theorem~\ref{thm:relative} & \texttt{relative\_via\_profile}, \texttt{relative\_subspaces}\\
Theorem~\ref{thm:uniform}, Corollary~\ref{cor:powers} & \texttt{uniform}, \texttt{uniform\_and\_powers}\\
Theorem~\ref{cor:generators} & \texttt{all\_lengths}, \texttt{generators}\\
Theorem~\ref{thm:finite} & \texttt{finite\_tests}, \texttt{homogeneous\_tests}\\
Theorem~\ref{thm:products} & \texttt{finite\_products}\\
Proposition~\ref{prop:coords} & \texttt{Block.lift\_coords}, \texttt{Block.lift\_fixWord}\\
Lemma~\ref{lem:jet} & \texttt{Word.form\_taylor}\\
Proposition~\ref{prop:rate}, Lemma~\ref{lem:grid} & \texttt{Block.sublevel}, \texttt{Block.grid\_estimate}\\
Theorem~\ref{thm:point} & \texttt{point}, \texttt{fixed\_growth}\\
Lemmas~\ref{lem:descent} and~\ref{lem:sum} & \texttt{Tensor.arbitrary\_extension}, \texttt{Tensor.sum\_bound}\\
Lemmas~\ref{lem:rows} and~\ref{lem:specialize} & \texttt{exact\_rows}, \texttt{Tensor.specialize\_equation}\\
Theorem~\ref{thm:mixed} & \texttt{product\_control}, \texttt{bundle\_control}\\
Proposition~\ref{prop:fixedmix} & \texttt{fixed\_bundle}, \texttt{fixed\_bundle\_extensions}\\
Theorem~\ref{thm:local}, Lemma~\ref{lem:swap-vanishing} & \texttt{Tensor.locality}, \texttt{Tensor.disjoint\_swaps}\\
Theorem~\ref{thm:incidence} & \texttt{Requests.expansion}\\
Proposition~\ref{prop:chunks} & \texttt{Requests.unlabelled\_encode}\\
Proposition~\ref{prop:graph} & \texttt{Requests.graph\_bounds}, \texttt{Requests.graph\_dyadic}\\
Proposition~\ref{prop:extract} & \texttt{Requests.unlabelled\_maximal}\\
Theorem~\ref{thm:leading}, arbitrary width & \texttt{Requests.unlabelled\_maxima}\\
Theorem~\ref{thm:leading}, dyadic width & \texttt{Requests.profile\_characteristic}\\
Corollary~\ref{cor:errors}, finite bounds & \texttt{Requests.unlabelled\_log}\\
Corollary~\ref{cor:errors}, cutoff & \texttt{Requests.unlabelled\_cutoff}\\
Corollary~\ref{cor:errors}, limits & \texttt{Requests.unlabelled\_limits}\\
Corollary~\ref{cor:poly-support} & \texttt{Requests.polynomial\_expansion}\\
Lemmas~\ref{lem:small} and~\ref{lem:layers} & \texttt{small\_rows}, \texttt{common\_layers}\\
Example~\ref{ex:w} & \texttt{Witness.word\_witness}\\
\hline
\end{tabular}
\end{table}

\paragraph{AI assistance.}
OpenAI Codex assisted with proofs, formalization, writing and verification.
ChatGPT reviewed an earlier draft and proposed extensions including the ordered bases.
Editing also drew on a summary of comments attributed to Claude and Gemini.

\end{document}